\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Quantitative Verification of Independently Randomised Teams},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\X}{\mathcal X}
\newcommand{\Pre}{\operatorname{Pre}}
\newcommand{\ER}{\exists\mathbb R}
\newcommand{\PER}{\mathrm{P}^{\exists\mathbb R}}
\newcommand{\Hit}{\mathrm{Hit}}

\title{Quantitative Verification of Independently Randomised Teams\\[0.6ex] \large A Nested Fixed-Point Test for Strict Safety Thresholds without Shared Randomness\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Approximate Nash Equilibrium Without Observable Mixing} (\href{https://doi.org/10.5281/zenodo.25175665}{doi:10.5281/zenodo.25175665}); \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); \emph{Curvature Bounds for Unique Equilibrium with Separable Utilities} (\href{https://doi.org/10.5281/zenodo.25142996}{doi:10.5281/zenodo.25142996}); \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}); and \emph{Linearizing Heterogeneous-Agent Models in Aggregate Shocks} (\href{https://doi.org/10.5281/zenodo.25167769}{doi:10.5281/zenodo.25167769}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 13 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent We study finite concurrent stochastic games in which a team of players randomises independently, so that the team's joint action at each step follows a product distribution, against an opponent, and in which strategies depend on the sequence of states only. Brice, Henzinger, Montaseri, Shafiee and Thejaswini (CAV 2026) asked whether such a team can guarantee, with probability greater than a given threshold, that a set of states is never reached. This is the threshold part of their Problem~4; its limit-sure part was settled by the same authors. We settle the threshold part. Below the team's uniform safety value the answer is yes and above it no. At the value it is yes exactly outside a set \(W_-\) given by a nested greatest and least fixed point of a predecessor operator whose replies must keep the value, must leave the current set with probability exactly zero, and must make progress bounded below uniformly over all locally optimal products. When the answer at the value is yes, no team policy with finite public memory witnesses it. For one player against one opponent, in a model where past actions are observed, the question at the value was characterised by Asadi, Brice and Henzinger (2026); here histories record states only, and we do not claim that our set coincides with theirs for a team of one. For reachability we characterise the states at which the team can attain its max-min value exactly; for one player this is a theorem of Bordais, Bouyer and Le Roux (2022), and, as there, attainment needs no memory when it is possible. On explicit rational arenas the strict safety threshold problem is complete for the existential theory of the reals, already with two team members, one live state and a fixed threshold equal to the safety value, and model checking the full quantitative logic IRATL is complete for polynomial time with an oracle for that theory. We do not address the exact complexity of the strict reachability threshold problem.
\end{abstract}


\section{Introduction}\label{sec:intro}

A team may agree on a policy in advance but lack a common source of randomness during play. Each member then draws its own action, and the team's joint action at each step follows a product distribution, not an arbitrary distribution on joint actions. Team games of this kind go back to the one-shot team-maxmin model of von Stengel and Koller \cite{vsk} and, for games on graphs, to de Alfaro and Faella \cite{daf}. Brice, Henzinger, Montaseri, Shafiee and Thejaswini \cite{randomise} study concurrent stochastic games of this kind, with histories that record states only, and introduce the logic IRATL (Individually Randomised ATL) to express what such a team can guarantee. At the end of their Section~6 they leave two problems open. The second reads \cite[Problem~4]{randomise}:
\begin{quote}
``Problem~4 (Safety problems) Given a game \(\mathcal G\), can the team guarantee (with probability greater than a given threshold, or limit-surely) that the set \(T\) is not eventually reached?''
\end{quote}
They explain that the safety threshold problem cannot be treated like its reachability counterpart: memoryless team strategies, which suffice for reachability thresholds, may not suffice for safety, and the min-max value need not equal the max-min value. The limit-sure part of Problem~4 was settled in their follow-up \cite{limitsure}, which shows that for safety limit-sure, almost-sure and sure winning coincide and are decidable in polynomial time, that limit-sure reachability is NP-complete, and that model checking qualitative IRATL is \(\mathrm P^{\mathrm{NP}}\)-complete.

This text settles the threshold part of Problem~4. Let \(1-m(s)\) be the best probability of safety that the team can guarantee uniformly against all opponent strategies from a state \(s\) (Section~\ref{sec:model}). Strict safety above \(t\) asks for one team policy under which every opponent strategy leaves probability of safety strictly greater than \(t\); the margin may depend on the opponent. Our results are as follows.
\begin{enumerate}
\item The hazard value \(m\) is the least solution of a Bellman inequality over product distributions and is attained by a stationary product policy (Lemma~\ref{lem:values}). The reachability half of this lemma is essentially Lemma~1 and Theorem~1 of \cite{randomise}.
\item Strict safety above \(t\) is possible if \(t<1-m(s)\) and impossible if \(t>1-m(s)\). At \(t=1-m(s)\) it is possible exactly when \(s\notin W_-\), where \(W_-\) is a nested greatest and least fixed point of an opponent predecessor (Theorem~\ref{thm:safety}). No team policy with finite public memory ever gives strict safety at the value (Proposition~\ref{prop:memory}).
\item The team attains its max-min reachability value exactly from \(s\) if and only if \(s\) lies in the largest ``ranked core'' \(W_+\), and one stationary product policy attains the value from all such states (Theorem~\ref{thm:reach}). For a team of one this is Theorem~28 of Bordais, Bouyer and Le Roux \cite{bbl}, and for value one it is the memoryless sufficiency for almost-sure reachability, \cite[Theorem~5]{randomise}.
\item On explicit rational arenas, strict safety is \(\ER\)-complete; hardness holds with two team members, one opponent, one live state and threshold \(3/5\), with safety value exactly \(3/5\) on every instance (Theorem~\ref{thm:safetycomplex}). Model checking full quantitative IRATL is \(\PER\)-complete (Theorem~\ref{thm:logic}).
\end{enumerate}

For a single player against one opponent, the question at the value was characterised shortly before this text by Asadi, Brice and Henzinger \cite{abh}. In two-player zero-sum concurrent games in which past actions are observed, they call a strategy hyperoptimal if it guarantees strictly more than the value against every opponent strategy. For absorbing games they characterise when a hyperoptimal strategy exists \cite[Theorems~15 and~18]{abh}, and for negative recursive games, safety games included, they characterise it by a set \(W\) \cite[Theorem~29]{abh}; they remark that a finite-memory strategy cannot be hyperoptimal, since the opponent then faces a finite Markov decision process in which best responses exist; they place the strict strategy problem for negative recursive games in \(\ER\) \cite[Theorem~31]{abh}, prove it square-root-sum-hard already for safety games \cite[Theorem~34]{abh}, and solve it in polynomial time for absorbing games, that is, games with one non-absorbing state \cite[Theorem~30]{abh}. What is done here is the team case, with independent randomisation and histories that record states only; we do not claim that our set \(W_-\) coincides with their set \(W\) for a team of one, and we compare the two in Section~\ref{sec:related}. Our hardness instances have one live state; for one player, in the model of \cite{abh}, where past actions are observed, the problem with one non-absorbing state is polynomial \cite[Theorem~30]{abh}. The two models differ, so this contrast suggests, but does not prove, that the hardness with one live state comes from the team.

Two further credits are owed at the outset. The one-shot core of our hardness proofs, a non-strict threshold for two independently randomising team members, is known to be \(\ER\)-hard: by Hansen \cite{hansen}, for the minmax value of three-player games, and by Brice, Henzinger and Thejaswini \cite[Lemma~5.7 of v1, Lemma~24 of v2]{dicey}, with the same device of two simplex copies that we use. What we add for strict safety is the reduction to strict safety exactly at the value. The \(\PER\) lower bound follows the register construction of \cite[Appendix~D]{limitsure}, which in turn uses the problem SNSAT of Laroussinie, Markey and Schnoebelen \cite{lms}.

We do not address the exact complexity of the strict reachability threshold problem, which \cite[Section~7]{randomise} leaves open (it is in \(\ER\), NP-hard and square-root-sum-hard there).

\emph{Organisation.} Section~\ref{sec:model} fixes the model and proves the lemma on values. Sections~\ref{sec:safety} and~\ref{sec:reach} treat safety and reachability at the value. Section~\ref{sec:complexity} gives the complexity results, Section~\ref{sec:examples} three exact examples, and Section~\ref{sec:related} related work and limits.

\section{Model and the two values}\label{sec:model}

\paragraph{Arenas.}
An arena has a finite set \(S\) of states, a team of members \(1,\ldots,n\) and one opponent. At a state \(s\) member \(i\) has a finite nonempty action set \(A_i(s)\) and the opponent a finite nonempty set \(B(s)\). For a team tuple \(a=(a_1,\ldots,a_n)\in\prod_iA_i(s)\) and \(b\in B(s)\), \(P(s,a,b;\cdot)\) is a probability distribution on \(S\). Write \(\X(s)=\prod_{i=1}^n\Delta(A_i(s))\) for the set of product distributions (\emph{products}) at \(s\). For \(x\in\X(s)\) and \(b\in B(s)\) let
\[
 P_{sxb}(s')=\sum_{a}\Bigl(\prod_{i=1}^nx_i(a_i)\Bigr)P(s,a,b;s'),\qquad P_{sxb}w=\sum_{s'}P_{sxb}(s')w(s'),\qquad P_{sxb}(U)=\sum_{s'\in U}P_{sxb}(s')
\]
for \(w\in\mathbb R^S\) and \(U\subseteq S\). The map \(x\mapsto P_{sxb}w\) is multilinear, hence continuous, and \(\X(s)\) is compact.

\paragraph{Information and strategies.}
A \emph{history} is a nonempty finite sequence of states \(h=s_0s_1\cdots s_k\); its last state is \(s_h=s_k\). No player observes past actions, its own included, except through the states they lead to, and a team member has no private memory. A \emph{team policy} \(\sigma=(\sigma_1,\ldots,\sigma_n)\) consists of behavioural strategies: \(\sigma_i\) maps each history \(h\) to a distribution \(\sigma_i(h)\in\Delta(A_i(s_h))\). At \(h\) the members draw their actions independently, so the team's joint action has the product law \(x_h=(\sigma_i(h))_i\in\X(s_h)\). An \emph{opponent strategy} \(\tau\) maps each history \(h\) to \(\tau(h)\in\Delta(B(s_h))\); it is \emph{deterministic} if every \(\tau(h)\) is a point mass. The team commits to its policy first; the opponent may then choose \(\tau\) knowing \(\sigma\), and its choice at \(h\) may depend on \(h\), but it does not see the current draws of the team: at \(h\) the team's action and the opponent's action are independent, so the next state has law \(\sum_b\tau(h)(b)P_{s_hx_hb}\). This defines a law \(\Pp^{\sigma,\tau}_s\) on infinite sequences of states started at \(s\). A policy is \emph{stationary} if \(\sigma_i(h)\) depends only on \(s_h\); we identify a stationary product policy with a vector \(x=(x(s))_{s\in S}\), \(x(s)\in\X(s)\). For a history \(h\) the \emph{residual policy} \(\sigma_h\) is the policy from \(s_h\) defined by \(\sigma_h(s_hh')=\sigma(hh')\), where \(hh'\) is the concatenation; it is again a team policy.

\paragraph{Several opponents.}
If the players outside the team are several, each with a behavioural strategy on histories, we merge them into one opponent whose actions are their joint actions. This changes no statement below. Indeed, any profile of behavioural strategies of the opponents, and any behavioural strategy \(\tau\) of the merged opponent, induces the same law of play as a probability mixture of deterministic merged strategies: draw independently, at every history \(h\), a joint action with law \(\tau(h)\); since a play visits each history at most once, the resulting random deterministic strategy produces the same law of play. A deterministic merged strategy is a deterministic profile. Hence a team policy gives a probability strictly above (or at least) \(t\) against every opponent profile if and only if it does so against every deterministic merged strategy, since an average of numbers that are all \(>t\) (or \(\ge t\)) is \(>t\) (or \(\ge t\)).

\paragraph{Objectives and values.}
Fix a set \(T\subseteq S\) of target states and make every state of \(T\) absorbing. Let \(\kappa_T=\inf\{k:S_k\in T\}\) and \(\Hit=\{\kappa_T<\infty\}\). Define the \emph{hazard value} and the \emph{reachability value}
\[
 m(s)=\inf_\sigma\sup_\tau\Pp^{\sigma,\tau}_s(\Hit),\qquad r(s)=\sup_\sigma\inf_\tau\Pp^{\sigma,\tau}_s(\Hit).
\]
For safety the team wants \(\Hit\) to fail; its best uniform guarantee is \(1-m(s)\). For reachability it wants \(\Hit\); its best uniform guarantee is \(r(s)\). We never use an interchange of \(\inf\) and \(\sup\), and none holds in general for teams.

\paragraph{Thresholds.}
Let \(t\in[0,1]\). \emph{Strict safety above \(t\)} holds at \(s\) if
\[
 \exists\sigma\ \forall\tau:\quad \Pp^{\sigma,\tau}_s(\kappa_T=\infty)>t ,
\]
and \emph{weak safety at \(t\)} if the same holds with \(\ge t\). \emph{Strict reachability above \(t\)} and \emph{weak reachability at \(t\)} are defined in the same way with \(\Hit\) in place of \(\{\kappa_T=\infty\}\). The margin \(\Pp^{\sigma,\tau}_s(\kappa_T=\infty)-t\) may depend on \(\tau\). These are the semantics of the operators \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{>t}\) and \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\ge t}\) of \cite[Section~6]{randomise}, and the model (histories of states, product laws, the team committing first, merged opponents) is the model of \cite[Section~2]{randomise}.

\paragraph{Finite public memory.}
A team policy has \emph{finite public memory} if there are a finite set \(M\), an initial element \(\mu_0\in M\), an update \(u:M\times S\to M\) and choices \(x(\mu,s)\in\X(s)\) such that at a history \(h=s_0\cdots s_k\) the team plays \(x(\mu_k,s_k)\), where \(\mu_{j+1}=u(\mu_j,s_{j+1})\). The memory is updated deterministically from the observed states. Strategies that draw a private random memory state are not team policies in our model (their behavioural form on state histories may need unbounded memory, as in the example after Proposition~\ref{prop:memory}); for them Proposition~\ref{prop:memory} below would be false, as the example after it shows.

\paragraph{Input encoding.}
For the complexity results an \emph{explicit rational arena} lists \(S\), \(T\), the number \(n\) of team members, the sets \(A_i(s)\) and \(B(s)\), and, for every \(s\), every team tuple \(a\), every \(b\) and every \(s'\), the rational number \(P(s,a,b;s')\) with numerator and denominator in binary. The input size is the total bit length of this table; in particular it is at least the number of team tuples. Thresholds are rationals in binary. Formulas are given as syntax trees with thresholds in binary. A state \(s\) is \emph{absorbing} if \(P(s,a,b;s)=1\) for every team tuple \(a\) and every \(b\in B(s)\), and \emph{live} otherwise.

\paragraph{Bellman operators.}
For \(w\in[0,1]^S\) put \((F_-w)(s)=(F_+w)(s)=1\) for \(s\in T\) and, for \(s\notin T\),
\[
 (F_-w)(s)=\min_{x\in\X(s)}\max_{b\in B(s)}P_{sxb}w,\qquad (F_+w)(s)=\max_{x\in\X(s)}\min_{b\in B(s)}P_{sxb}w .
\]
The minimum and the maximum are attained, since \(\X(s)\) is compact and the maximum (minimum) of finitely many continuous functions is continuous. Both operators are monotone and satisfy \(\|F_\pm w-F_\pm w'\|_\infty\le\|w-w'\|_\infty\). A \emph{supersolution} of \(F_-\) (of \(F_+\)) is a vector \(w\in[0,1]^S\) with \(w=1\) on \(T\) and \(F_-w\le w\) (\(F_+w\le w\)).

\begin{lemma}[Values and attainment]\label{lem:values}
\begin{enumerate}
\item[(a)] \(m\) is the least supersolution of \(F_-\) and satisfies \(m=F_-m\). Any stationary product policy \(x\) with \(\max_bP_{sx(s)b}m\le m(s)\) for every \(s\notin T\) (and such \(x\) exists) satisfies \(\sup_\tau\Pp^{x,\tau}_s(\Hit)=m(s)\) for every \(s\).
\item[(b)] For every team policy \(\sigma\) and state \(s\) the infimum \(\inf_\tau\Pp^{\sigma,\tau}_s(\Hit)\) is attained.
\item[(c)] \(r=\lim_Nr_N\) with \(r_N=F_+^N\ind_T\); \(r\) is the least supersolution of \(F_+\) and its least fixed point.
\item[(d)] For every \(\epsilon>0\) there is one stationary product policy \(y\) with \(\inf_\tau\Pp^{y,\tau}_s(\Hit)\ge r(s)-\epsilon\) for every \(s\).
\end{enumerate}
\end{lemma}

The proof uses only compactness of \(\X(s)\) and continuity of \(x\mapsto P_{sxb}w\); it uses no convexity and no minimax theorem. Parts (b)--(d) are essentially Lemma~1 and Theorem~1 of \cite{randomise}, whose proof of Theorem~3 also uses discounting; we include short proofs for completeness. For one player, (a) and (d) are classical: values are least fixed points of the one-step operator \cite{dam}, the safety player has memoryless optimal strategies and the reachability player memoryless \(\epsilon\)-optimal ones \cite{cdh}; existence of the minmax value of one player against independently randomising opponents in general stochastic games is due to Neyman \cite{neyman2003}.

\begin{proof}
\emph{(a), the equation \(m=F_-m\).} On \(T\) both sides equal one. Let \(s\notin T\) and \(\epsilon>0\). Take a policy \(\sigma\) with \(\sup_\tau\Pp^{\sigma,\tau}_s(\Hit)\le m(s)+\epsilon\), and let \(x\) be its product at the history \(s\). For each \(b\), let the opponent play \(b\) at \(s\) and, after each successor \(s'\), a strategy that gives probability at least \(\sup_{\tau'}\Pp^{\sigma_{ss'},\tau'}_{s'}(\Hit)-\epsilon\ge m(s')-\epsilon\) against the residual policy \(\sigma_{ss'}\); the inequality holds because \(\sigma_{ss'}\) is a team policy from \(s'\). The continuation may depend on \(s'\) because opponent strategies depend on histories. This gives \(m(s)+\epsilon\ge P_{sxb}m-\epsilon\) for every \(b\), so \((F_-m)(s)\le m(s)+2\epsilon\). Conversely let \(x^*\) attain the minimum in \((F_-m)(s)\), and let the team play \(x^*\) at \(s\) and after each successor \(s'\) a policy whose supremum is at most \(m(s')+\epsilon\). Against any \(\tau\), \(\Pp(\Hit)=\sum_b\tau(s)(b)\sum_{s'}P_{sx^*b}(s')\Pp(\Hit\mid ss')\le\max_bP_{sx^*b}(m+\epsilon)=(F_-m)(s)+\epsilon\). Hence \(m(s)\le(F_-m)(s)+\epsilon\). Thus \(m=F_-m\), and \(m\) is a supersolution.

\emph{(a), leastness and attainment.} Let \(w\) be a supersolution of \(F_-\). For \(s\notin T\) choose \(x(s)\) attaining the minimum in \((F_-w)(s)\), so \(P_{sx(s)b}w\le w(s)\) for every \(b\). Against any opponent strategy \(\tau\), at a history \(h\) with \(s_h\notin T\), \(\Ee[w(S_{k+1})\mid h]=\sum_b\tau(h)(b)P_{s_hx(s_h)b}w\le w(s_h)\), and on \(T\), which is absorbing, \(w=1\) is constant. Hence \(w(S_k)\) is a supermartingale and \(\Ee\,w(S_k)\le w(s)\). Since \(w\ge0\), \(w=1\) on \(T\) and \(T\) is absorbing, \(\Pp(\kappa_T\le k)=\Pp(S_k\in T)\le\Ee\,w(S_k)\le w(s)\); letting \(k\to\infty\) gives \(\Pp^{x,\tau}_s(\Hit)\le w(s)\). Therefore \(m(s)\le\sup_\tau\Pp^{x,\tau}_s(\Hit)\le w(s)\). With \(w=m\) this gives the last claim of (a), since every \(x\) with \(\max_bP_{sx(s)b}m\le m(s)\) is a choice of minimisers for \(w=m\).

\emph{(c), finite horizons.} Let \(V_N(\sigma,s)=\inf_\tau\Pp^{\sigma,\tau}_s(\kappa_T\le N)\). We show \(\sup_\sigma V_N(\sigma,s)=r_N(s)\) by induction on \(N\); for \(N=0\) both sides are \(\ind_T(s)\). Let \(s\notin T\) and let \(x\) be the product of \(\sigma\) at \(s\). The opponent may choose its action at \(s\) and its continuation after each successor separately, and the probability is linear in its action at \(s\), so \(V_N(\sigma,s)=\min_b\sum_{s'}P_{sxb}(s')V_{N-1}(\sigma_{ss'},s')\le\min_bP_{sxb}r_{N-1}\le(F_+r_{N-1})(s)\). Conversely, let the team play a maximiser \(x\) in \((F_+r_{N-1})(s)\) and after each successor \(s'\) a policy with \(V_{N-1}\ge r_{N-1}(s')-\epsilon\); the continuation may depend on \(s'\) because policies depend on histories. Then \(V_N\ge(F_+r_{N-1})(s)-\epsilon\). Only ``team first, then opponent'' is used.

\emph{(b) and \(r=\lim r_N\).} Fix \(\sigma\) and \(s\). The set of opponent strategies is a countable product of simplices \(\Delta(B(s_h))\), one for each history, and is compact in the product topology. The function \(f_N(\tau)=\Pp^{\sigma,\tau}_s(\kappa_T\le N)\) depends polynomially on finitely many coordinates of \(\tau\), so it is continuous; \(f_N\) increases in \(N\) to \(f(\tau)=\Pp^{\sigma,\tau}_s(\Hit)\). Let \(c=\sup_N\min_\tau f_N(\tau)\). The sets \(K_N=\{\tau:f_N(\tau)\le c\}\) are closed and nonempty, and \(K_{N+1}\subseteq K_N\) because \(f_{N+1}\ge f_N\). By compactness some \(\tau^*\) lies in all of them, so \(f(\tau^*)=\lim_Nf_N(\tau^*)\le c\). Since \(f\ge f_N\) for every \(N\), \(\inf_\tau f\ge c\). Hence \(\inf_\tau f=c=f(\tau^*)\): the infimum is attained, which is (b), and \(\inf_\tau f=\sup_N\inf_\tau f_N\). Taking the supremum over \(\sigma\) and exchanging the two suprema gives \(r(s)=\sup_N\sup_\sigma V_N(\sigma,s)=\sup_Nr_N(s)\). The sequence \(r_N\) increases, since \(r_1\ge\ind_T=r_0\) and \(F_+\) is monotone.

\emph{(c), fixed point and leastness.} \(F_+\) is continuous, so \(F_+r=\lim F_+r_N=\lim r_{N+1}=r\). If \(w\) is a supersolution, then \(\ind_T\le w\), so \(r_N=F_+^N\ind_T\le F_+^Nw\le w\) by monotonicity and \(F_+w\le w\); hence \(r\le w\). Every fixed point with value one on \(T\) is a supersolution, so \(r\) is also the least fixed point.

\emph{(d).} For \(\beta\in(0,1)\) define \(G_\beta w=1\) on \(T\) and \((G_\beta w)(s)=\beta(F_+w)(s)\) off \(T\). \(G_\beta\) is a \(\beta\)-contraction in the sup norm; let \(v_\beta\) be its fixed point and \(y(s)\) a maximiser in \((F_+v_\beta)(s)\). Against any \(\tau\), \(Y_k=\beta^{k\wedge\kappa_T}v_\beta(S_{k\wedge\kappa_T})\) is a submartingale: off \(T\), \(\Ee[\beta^{k+1}v_\beta(S_{k+1})\mid h]\ge\beta^{k+1}\min_bP_{s_hy(s_h)b}v_\beta=\beta^kv_\beta(s_h)\). Hence \(v_\beta(s)\le\Ee\,Y_k\le\Pp(\kappa_T\le k)+\beta^k\), and letting \(k\to\infty\), \(\Pp^{y,\tau}_s(\Hit)\ge v_\beta(s)\). By induction on \(N\), \(z_N:=G_\beta^N\ind_T\ge\beta^Nr_N\) everywhere: on \(T\) the left side is one, and off \(T\), using \(z_{N-1}\ge\beta^{N-1}r_{N-1}\) and the positive homogeneity of \(w\mapsto\max_x\min_bP_{sxb}w\), \((G_\beta z_{N-1})(s)=\beta\max_x\min_bP_{sxb}z_{N-1}\ge\beta^N\max_x\min_bP_{sxb}r_{N-1}=\beta^Nr_N(s)\). Since \(\ind_T\le v_\beta\), monotonicity gives \(v_\beta=G_\beta^Nv_\beta\ge G_\beta^N\ind_T\ge\beta^Nr_N\). Given \(\epsilon\), choose \(N\) with \(r_N\ge r-\epsilon/2\) on the finite set \(S\), then \(\beta\) with \(\beta^N\ge1-\epsilon/2\).
\end{proof}

The value \(r\) is the \emph{least} fixed point of \(F_+\); larger fixed points can exist. At a state \(q\) where the team has one action and the opponent chooses between a lottery that reaches \(T\) or an absorbing state \(z\notin T\) with probability \(1/2\) each and a return to \(q\), \((F_+w)(q)=\min\{(1+w(z))/2,w(q)\}\), so \(w(z)=0\) and any \(w(q)\in[0,1/2]\) give a fixed point, while \(r(q)=0\) because the opponent can return forever. For safety the corresponding remark is that a fixed point of \(F_-\) above \(m\) is a supersolution but not the value.

For reachability, strict reachability above \(t\) holds at \(s\) if and only if \(t<r(s)\): if \(t<r(s)\), Lemma~\ref{lem:values}(d) gives a stationary product with guarantee above \(t\); if a policy gives probability \(>t\) against every \(\tau\), then by (b) its attained infimum exceeds \(t\), so \(r(s)>t\). For safety the corresponding statement fails at \(t=1-m(s)\), because against a fixed team policy the opponent's supremum need not be attained. This is the subject of the next section.

\section{Strict safety at the value}\label{sec:safety}

\paragraph{Locally optimal products and tight replies.}
For \(s\in S\) let \(\X_-(s)=\{x\in\X(s):P_{sxb}m\le m(s)\text{ for every }b\in B(s)\}\), the \emph{locally optimal} products. It is nonempty, since \(m=F_-m\) and the minimum in \(F_-\) is attained (Lemma~\ref{lem:values}(a)). A reply \(b\) is \emph{tight} at \((s,x)\) if \(P_{sxb}m=m(s)\). Every \(x\in\X_-(s)\) has at least one tight reply, because \(\max_bP_{sxb}m\ge(F_-m)(s)=m(s)\). Let \(D=T\cup\{s:m(s)=0\}\).

\begin{definition}[Opponent predecessor and the set \(W_-\)]\label{def:wminus}
For \(U,Y\subseteq S\) let \(\Pre_-(Y,U)\) be the set of states \(s\in Y\setminus D\) for which there is \(d>0\) such that for every \(x\in\X_-(s)\) there is \(b\in B(s)\) with
\[
 b\text{ tight at }(s,x),\qquad P_{sxb}(S\setminus Y)=0,\qquad P_{sxb}(U)\ge d .
\]
For fixed \(Y\supseteq D\) let \(U_0=D\) and \(U_{k+1}=U_k\cup\Pre_-(Y,U_k)\), and let \(A_-(Y)\) be the limit. Let \(Y_0=S\) and \(Y_{j+1}=A_-(Y_j)\), and let \(W_-\) be the limit.
\end{definition}

The reply may depend on the product, the probability of leaving \(Y\) must be exactly zero, and the progress bound \(d\) must hold uniformly over all locally optimal products.

\begin{lemma}[Structure of \(W_-\)]\label{lem:structure}
\(\Pre_-(Y,U)\subseteq Y\setminus D\), and \(\Pre_-\) is monotone in both arguments. Hence the inner sequence increases and is stable after at most \(|S|\) steps, \(D\subseteq A_-(Y)\subseteq Y\), \(A_-\) is monotone, the outer sequence decreases and is stable after at most \(|S|\) steps, and
\[
 W_-=\nu Y.\,\mu U.\,\bigl(D\cup\Pre_-(Y,U)\bigr),
\]
that is, \(A_-(Y)\) is the least fixed point of \(U\mapsto D\cup\Pre_-(Y,U)\) and \(W_-\) is the greatest fixed point of \(A_-\). In particular \(D\subseteq W_-=A_-(W_-)\).
\end{lemma}

\begin{proof}
The inclusion is part of the definition. If \(U\subseteq U'\), then \(P_{sxb}(U')\ge P_{sxb}(U)\), so a witness \(d\) for \(U\) works for \(U'\); if \(Y\subseteq Y'\), then \(P_{sxb}(S\setminus Y')\le P_{sxb}(S\setminus Y)\), so \(P_{sxb}(S\setminus Y)=0\) implies \(P_{sxb}(S\setminus Y')=0\). The inner sequence increases inside \(Y\), so it is stable after at most \(|S|\) steps, at the least fixed point of \(U\mapsto D\cup\Pre_-(Y,U)\) (each \(U_k\) is contained in every fixed point, by induction). If \(Y\subseteq Y'\), induction on \(k\) gives \(U_k(Y)\subseteq U_k(Y')\), so \(A_-\) is monotone. Since \(A_-(Y)\subseteq Y\), the outer sequence decreases and is stable after at most \(|S|\) steps, at a fixed point \(W_-\) of \(A_-\); if \(Y=A_-(Y)\), then \(Y\subseteq Y_j\) for every \(j\) by induction and monotonicity, so \(W_-\) is the greatest fixed point.
\end{proof}

Each evaluation of \(\Pre_-\) is a question about the real numbers \(m(s)\), which are algebraic but in general irrational; Section~\ref{sec:complexity} decides strict safety without computing them. The order of the two fixed points matters. Let \(s_1\) go to a bad state in \(T\) with probability \(1/4\), to an absorbing good state with probability \(1/4\) and to \(s_2\) with probability \(1/2\), and let \(s_2\) go to \(s_1\); nobody has a choice. Then \(m(s_1)=m(s_2)=1/2\), the only opponent attains it, and strict safety at the value is impossible at both states. The definition gives \(W_-=S\): \(s_1\in\Pre_-(S,D)\) with \(d=1/2\), and then \(s_2\in\Pre_-(S,D\cup\{s_1\})\). The other order \(\mu U.\nu Y.(D\cup\Pre_-(Y,U))\) gives only \(D\): with \(U=D\), the greatest fixed point in \(Y\) drops \(s_2\), which makes no progress into \(D\), and then drops \(s_1\), which leaves \(D\cup\{s_1\}\) with probability \(1/2\).

\begin{lemma}[One-step relations]\label{lem:onestep}
Fix a team policy \(\sigma\). For a history \(h\) let \(H(h)=\sup_\tau\Pp^{\sigma_h,\tau}_{s_h}(\Hit)\) and \(L(h)=\min_\tau\Pp^{\sigma_h,\tau}_{s_h}(\Hit)\) (attained by Lemma~\ref{lem:values}(b)). Then \(H(h)\ge m(s_h)\) and \(L(h)\le r(s_h)\); if \(s_h\in T\), \(H(h)=L(h)=1\); and if \(s_h\notin T\), with \(x_h\) the product of \(\sigma\) at \(h\),
\[
 H(h)=\max_b\sum_{s'}P_{s_hx_hb}(s')H(hs'),\qquad L(h)=\min_b\sum_{s'}P_{s_hx_hb}(s')L(hs') .
\]
Consequently, if \(H(h)=m(s_h)\) and \(s_h\notin T\), then \(x_h\in\X_-(s_h)\), and \(H(hs')=m(s')\) for every tight reply \(b\) at \((s_h,x_h)\) and every \(s'\) with \(P_{s_hx_hb}(s')>0\).
\end{lemma}

\begin{proof}
\(\sigma_h\) is a team policy from \(s_h\), which gives the two inequalities. For \(s_h\notin T\) and any \(\tau\), the probability of \(\Hit\) from \(h\) is \(\sum_b\tau(h)(b)\sum_{s'}P_{s_hx_hb}(s')\Pp(\Hit\mid hs')\), and \(\Pp(\Hit\mid hs')\) lies between \(L(hs')\) and \(H(hs')\); this gives ``\(\le\max\)'' and ``\(\ge\min\)''. Conversely, for each \(b\) the opponent may play \(b\) at \(h\) and after each successor \(s'\) a continuation that is \(\epsilon\)-optimal (for \(H\)) or optimal (for \(L\)) against \(\sigma_{hs'}\), since its strategy may depend on \(s'\). For the last claim, if some \(b\) had \(P_{s_hx_hb}m>m(s_h)\), then \(H(h)\ge\sum_{s'}P_{s_hx_hb}(s')H(hs')\ge P_{s_hx_hb}m>m(s_h)\). For a tight \(b\), \(m(s_h)=H(h)\ge\sum_{s'}P_{s_hx_hb}(s')H(hs')\ge P_{s_hx_hb}m=m(s_h)\), so equality holds termwise, since \(H(hs')\ge m(s')\).
\end{proof}

The team's side of the theorem rests on the following lemma, which we use again in Section~\ref{sec:complexity}.

\begin{lemma}[Band systems]\label{lem:bands}
Let \(C_1,\ldots,C_\ell\) be pairwise disjoint subsets of \(S\setminus D\) and let \(E_k=C_1\cup\cdots\cup C_{k-1}\). Suppose that for every \(k\), every \(s\in C_k\) and every \(\delta>0\) there is \(x_\delta(s)\in\X_-(s)\) such that every reply \(b\) tight at \((s,x_\delta(s))\) satisfies
\[
 P_{sx_\delta(s)b}(E_k)>0\qquad\text{or}\qquad P_{sx_\delta(s)b}(C_k)>1-\delta .
\]
Then for every \(k\) and every \(s\in C_k\) there is a team policy \(\pi_k\) with \(\Pp^{\pi_k,\tau}_s(\Hit)<m(s)\) for every opponent strategy \(\tau\), and \(\sup_\tau\Pp^{\pi_k,\tau}_s(\Hit)=m(s)\).
\end{lemma}

\begin{proof}
Fix \(\delta_j>0\) with \(\sum_{j\ge0}\delta_j\le1/2\), and fix a stationary product \(x^*\) with \(x^*(s)\in\X_-(s)\) for every \(s\). Define \(\pi_k\) by induction on \(k\). Started at a state of \(C_k\), until the first entry into \(E_k\), \(\pi_k\) plays at a history \(s_0\cdots s_j\) the product \(x_{\delta_j}(s_j)\) if \(s_j\in C_k\) and \(x^*(s_j)\) otherwise. At the first entry into \(E_k\), at a state of some \(C_i\) with \(i<k\), it switches for ever to \(\pi_i\), started afresh at that state: at later histories it plays what \(\pi_i\) plays at the part of the history from the entry on. Every product played by \(\pi_k\) lies in \(\X_-\).

We prove \(\Pp^{\pi_k,\tau}_s(\Hit)<m(s)\) by induction on \(k\). By the paragraph on several opponents in Section~\ref{sec:model} it suffices to treat a deterministic \(\tau\). Let \(M_j=m(S_j)\). Since every product played is locally optimal and \(T\) is absorbing, \(M_j\) is a bounded supermartingale; it converges almost surely to some \(M_\infty\), and \(\Ee M_\infty\le m(s)\). On \(\Hit\), \(M_\infty=1\), so \(\ind_\Hit\le M_\infty\) and \(\Pp(\Hit)\le m(s)\); this gives \(\sup_\tau\le m(s)\), and \(\sup_\tau\ge m(s)\) holds by the definition of \(m\). For strictness there are three cases.

(a) At some history of positive probability \(\tau\) plays a reply \(b\) that is not tight for the product played there. That step has strictly negative drift \(P_{s_hx_hb}m-m(s_h)<0\), so \(\Ee M_{j+1}<\Ee M_j\le m(s)\) for its length \(j\), and \(\Pp(\Hit)\le\Ee M_\infty<m(s)\).

(b) Otherwise, suppose that the first entry time \(\varsigma\) into \(E_k\) is finite with positive probability. At an entry history \(h\) the residual opponent is deterministic and the residual team policy is \(\pi_i\) started at \(s_h\in C_i\), \(i<k\); by the induction hypothesis \(g(h):=\Pp(\Hit\mid h)<m(s_h)\). Write \(M_\varsigma=M_\infty\) on \(\{\varsigma=\infty\}\). Optional stopping for the bounded supermartingale gives \(\Ee M_\varsigma\le m(s)\). Hence
\[
 \Pp(\Hit)=\Ee\bigl[g(h_\varsigma)\ind_{\{\varsigma<\infty\}}\bigr]+\Pp(\Hit,\varsigma=\infty)\le\Ee M_\varsigma-\Ee\bigl[(m(S_\varsigma)-g(h_\varsigma))\ind_{\{\varsigma<\infty\}}\bigr]<m(s),
\]
where \(h_\varsigma\) is the history at entry and we used \(\ind_\Hit\le M_\infty\) on \(\{\varsigma=\infty\}\).

(c) Otherwise every reply played at a history of positive probability is tight and \(\varsigma=\infty\) almost surely. Let \(h=s_0\cdots s_j\) have positive probability with all \(s_0,\ldots,s_j\in C_k\). The product there is \(x_{\delta_j}(s_j)\) and the reply \(b=\tau(h)\) is tight; \(P_{s_jx_{\delta_j}(s_j)b}(E_k)>0\) would make \(\varsigma\) finite with positive probability, so \(P_{s_jx_{\delta_j}(s_j)b}(C_k)>1-\delta_j\). By the union bound the probability that play ever leaves \(C_k\) is at most \(\sum_j\delta_j\le1/2\). On the event \(G\) that play stays in \(C_k\) for ever, \(T\) is not reached, since \(C_k\cap T=\emptyset\), and \(M_\infty\ge\mu_k:=\min_{C_k}m>0\), since \(C_k\cap D=\emptyset\). Hence \(\Pp(\Hit)\le\Ee[M_\infty]-\Ee[M_\infty\ind_G]\le m(s)-\mu_k/2<m(s)\).

The case analysis does not need a margin that is uniform in \(\tau\); the margin depends on the opponent.
\end{proof}

\begin{theorem}[Strict safety threshold]\label{thm:safety}
Let \(s\in S\) and \(t\in[0,1]\). Strict safety above \(t\) holds at \(s\) if \(t<1-m(s)\), and fails if \(t>1-m(s)\). At \(t=1-m(s)\) it holds if and only if \(s\notin W_-\).
\end{theorem}

\begin{proof}
\emph{Off the value.} If \(t<1-m(s)\), a stationary product of Lemma~\ref{lem:values}(a) gives \(\Pp(\Hit)\le m(s)<1-t\) against every opponent. If \(t>1-m(s)\), every policy has \(\sup_\tau\Pp^{\sigma,\tau}_s(\Hit)\ge m(s)>1-t\), so some opponent leaves probability of safety below \(t\).

\emph{At the value, \(s\in W_-\) implies failure.} Let \(t=1-m(s)\) and fix a policy \(\sigma\). If \(H(s)>m(s)\) (notation of Lemma~\ref{lem:onestep}), some opponent gives \(\Pp(\Hit)>m(s)=1-t\). Let \(H(s)=m(s)\). Let \(U_0=D\) and \(U_k=U_{k-1}\cup\Pre_-(W_-,U_{k-1})\); by Lemma~\ref{lem:structure} \(U_K=W_-\) for some \(K\le|S|\). A state of \(W_-\setminus D\) has \emph{rank} \(k\) if it lies in \(U_k\setminus U_{k-1}\); for each such state fix a witness \(d>0\) of its membership in \(\Pre_-(W_-,U_{k-1})\), and let \(d_0>0\) be the least of these finitely many witnesses. Define a deterministic opponent strategy: at a history \(h\) with \(s_h\in W_-\setminus D\) of rank \(k\) and \(x_h\in\X_-(s_h)\), play a reply \(b\) that is tight at \((s_h,x_h)\) with \(P_{s_hx_hb}(S\setminus W_-)=0\) and \(P_{s_hx_hb}(U_{k-1})\ge d_0\); such a \(b\) exists because the witness \(d\) works for every locally optimal product. At other histories play a fixed reply. The opponent may do this because it knows \(\sigma\), hence \(x_h\).

Let \(\kappa_D\) be the first time play is in \(D\). By induction on the length, every history \(h\) of positive probability that does not visit \(D\) before its last state satisfies \(s_h\in W_-\), \(H(h)=m(s_h)\), and, if \(s_h\notin D\), \(x_h\in\X_-(s_h)\): at the root this is Lemma~\ref{lem:onestep}; if it holds at \(h\) with \(s_h\notin D\), the reply played is tight, its successors lie in \(W_-\), and Lemma~\ref{lem:onestep} gives \(H(hs')=m(s')\) and, for \(s'\notin D\), \(x_{hs'}\in\X_-(s')\). Hence before \(\kappa_D\) every reply is tight, so \(m(S_{j\wedge\kappa_D})\) is a bounded martingale, and from every such history the rank decreases with probability at least \(d_0\) at each step, so \(D\) is reached within \(K\) steps with probability at least \(d_0^K\). Therefore \(\kappa_D<\infty\) almost surely, and optional stopping gives \(\Ee\,m(S_{\kappa_D})=m(s)\). Since \(m=1\) on \(T\) and \(m=0\) on \(D\setminus T\), the probability of arriving in \(T\) before \(D\setminus T\) equals \(m(s)\), and \(\Pp(\Hit)\ge m(s)=1-t\). So \(\sigma\) is not a witness.

\emph{At the value, \(s\notin W_-\) implies success.} Let \(Y_0=S\supsetneq Y_1\supsetneq\cdots\supsetneq Y_K=W_-\) be the distinct sets of the outer iteration and \(C_j=Y_j\setminus Y_{j+1}\), so that \(C_0\cup\cdots\cup C_{j-1}=S\setminus Y_j\). Each \(C_j\) avoids \(D\), since \(D\subseteq Y_{j+1}\). Let \(s\in C_j\). Since \(Y_{j+1}=A_-(Y_j)\) is a fixed point of \(U\mapsto D\cup\Pre_-(Y_j,U)\) and \(s\in Y_j\setminus Y_{j+1}\), \(s\notin\Pre_-(Y_j,Y_{j+1})\): for every \(\delta>0\) there is \(x_\delta(s)\in\X_-(s)\) such that every tight \(b\) has \(P_{sx_\delta(s)b}(S\setminus Y_j)>0\) or \(P_{sx_\delta(s)b}(Y_{j+1})<\delta\). In the second case, if \(P_{sx_\delta(s)b}(S\setminus Y_j)=0\), then \(P_{sx_\delta(s)b}(C_j)=1-P_{sx_\delta(s)b}(Y_{j+1})>1-\delta\). So the bands \(C_0,C_1,\ldots,C_{K-1}\), in this order, satisfy the hypothesis of Lemma~\ref{lem:bands}, which gives a policy with \(\Pp(\Hit)<m(s)\), that is, safety probability \(>t\), against every opponent.
\end{proof}

\begin{proposition}[No finite public memory at the value]\label{prop:memory}
Let \(\sigma\) be a team policy with finite public memory and \(s\in S\). Some deterministic opponent strategy \(\tau\) gives \(\Pp^{\sigma,\tau}_s(\Hit)\ge m(s)\). Hence no such policy gives strict safety above \(1-m(s)\), at any state.
\end{proposition}

\begin{proof}
Let \(\sigma\) be given by \((M,\mu_0,u,x)\). Against \(\sigma\) the opponent faces the finite Markov decision process with states \(S\times M\), actions \(B(s)\) at \((s,\mu)\) and transitions \((s,\mu)\to(s',u(\mu,s'))\) with probability \(P_{sx(\mu,s)b}(s')\). The memory element is a function of the state history, so opponent strategies on state histories and strategies in this process induce the same laws of play. In a finite Markov decision process the maximal probability of reaching a set of states is attained by a deterministic stationary strategy \cite{puterman,bk}; let \(\tau\) be the corresponding opponent strategy on state histories. Then \(\Pp^{\sigma,\tau}_s(\Hit)=\sup_{\tau'}\Pp^{\sigma,\tau'}_s(\Hit)\ge m(s)\).
\end{proof}

The argument is the one Asadi, Brice and Henzinger give for one player \cite{abh}: against a finite-memory strategy the opponent faces a finite Markov decision process, where best responses exist. The proposition is stronger than the statement that witnesses at the value need infinite memory: it holds at every state, whether or not strict safety at the value is possible there. It needs the memory to be updated deterministically from the states. In the Hide-or-Run game of de Alfaro, Henzinger and Kupferman \cite{dahk}, a team of one (the thrower) at a live state chooses Throw or Wait and the opponent (the runner) Hide or Run; Hide with Throw and Run with Wait lead to the runner's home \(T\), Run with Throw to an absorbing safe state, and Hide with Wait back to the live state. Here \(m=1\) at the live state. A thrower who draws privately at the start whether to be active (probability \(1/2\)), and when active throws with probability \(1/2\) at each step, while otherwise never throwing, gives positive probability of safety against every runner: against a runner who hides until step \(k\) and then runs, safety holds when the thrower is active and throws for the first time at step \(k\), with probability \(2^{-k-2}\); against a runner who always hides, safety holds when the thrower is dormant, with probability \(1/2\). Such a private random memory is not available to a team member in our model.

\begin{corollary}[Finitely many locally optimal products]\label{cor:singletons}
If \(\X_-(s)\) is finite for every \(s\notin D\), then \(W_-=S\), and strict safety at the value is impossible at every state.
\end{corollary}

\begin{proof}
We first treat the case of single points. Let \(\X_-(s)=\{x(s)\}\) for \(s\notin D\) and choose \(x(s)\in\X_-(s)\) for \(s\in D\). By Lemma~\ref{lem:values}(a) the stationary policy \(x\) satisfies \(\sup_\tau\Pp^{x,\tau}_{s}(\Hit)=m(s)\) for every \(s\). The opponent faces a finite Markov decision process; let \(\tau^*\) be a deterministic stationary strategy that maximises the probability of \(\Hit\) from every state simultaneously \cite{puterman,bk}. Its value is \(m\). At each \(s\notin T\) the reply \(\tau^*(s)\) is tight: the value \(m(s)\) of \(\tau^*\) from \(s\) equals \(P_{sx(s)\tau^*(s)}m\), and a reply that is not tight would make this smaller than \(m(s)\). Under \((x,\tau^*)\) play is a finite Markov chain in which \(m\) is harmonic off \(T\); on a closed recurrent class \(K\) disjoint from \(T\) the probability of \(\Hit\) is zero, and it equals \(m\), so \(K\subseteq D\). Hence from every state \(D\) is reached with positive probability within \(|S|\) steps. Now let \(U_0=D\) and suppose \(U\supseteq D\) does not contain all of \(S\). Some \(s\notin U\) has \(P_{sx(s)\tau^*(s)}(U)>0\) (take a state outside \(U\) whose successor under the chain on a shortest path to \(D\) lies in \(U\)). Since \(x(s)\) is the only locally optimal product, \(b=\tau^*(s)\) and \(d=P_{sx(s)b}(U)\) witness \(s\in\Pre_-(S,U)\). So \(A_-(S)=S\), and \(W_-=S\).

Now let every \(\X_-(s)\), \(s\notin D\), be finite, and suppose \(W_-\ne S\). Let \(C_0,C_1,\ldots\) be the bands of the proof of Theorem~\ref{thm:safety}, and let \(Y_j\) be the outer sets there. For \(s\in C_j\) and \(\delta=1/n\) that proof gives \(x_{1/n}(s)\in\X_-(s)\) such that every tight reply \(b\) has \(P_{sx_{1/n}(s)b}(S\setminus Y_j)>0\) or \(P_{sx_{1/n}(s)b}(C_j)>1-1/n\). Since \(\X_-(s)\) is finite, one product \(\bar x(s)\) occurs for infinitely many \(n\), and then every tight reply \(b\) at \((s,\bar x(s))\) has \(P_{s\bar x(s)b}(S\setminus Y_j)>0\) or \(P_{s\bar x(s)b}(C_j)=1\). So the bands, in the order of that proof, satisfy the hypothesis of Lemma~\ref{lem:bands} with \(x_\delta(s)=\bar x(s)\) for every \(\delta\), and the policy built in the proof of Lemma~\ref{lem:bands} for a band state has finite public memory: the memory is the index of the band whose policy is being followed, replaced by \(i\) when play enters the band with index \(i\) smaller than the current index, and with index \(i\) the policy plays \(\bar x(s)\) at states \(s\) of that band and \(x^*(s)\) elsewhere. By Lemma~\ref{lem:bands} it gives \(\Pp(\Hit)<m(s)\) against every opponent strategy from a state \(s\) of a band, which contradicts Proposition~\ref{prop:memory}. Hence \(W_-=S\).
\end{proof}

Strict safety at the value therefore needs infinitely many locally optimal products at some state outside \(D\); since \(\X_-(s)\) is a semialgebraic set, it then contains a curve, so a continuum of them. In Example~\ref{ex:safety} every product is locally optimal.

\paragraph{The two conditions of the predecessor.}
Exactly zero probability of leaving \(Y\) is needed because, in Lemma~\ref{lem:bands}, any positive probability of entering an earlier band already makes the team strict (case (b)). For example, take the states \(s\), \(\mathrm{bad}\) and \(\mathrm{good}\) of Example~\ref{ex:safety}, without \(f\), and add a state \(s_1\) with two replies and no team choice: \(R\) exits to bad with probability \((1-\epsilon)2/5\), to good with probability \((1-\epsilon)3/5\) and moves to the state \(s\) of Example~\ref{ex:safety} with probability \(\epsilon\in(0,1)\); \(Q\) exits to bad with probability \(1/5\) and to good otherwise. Then \(m(s_1)=2/5\) and \(R\) is the only tight reply, with progress \(1-\epsilon\) into \(D\). In the first outer round \(s_1\in A_-(S)\); in the second, \(Y_1=D\cup\{s_1\}\) and \(R\) leaves it with probability \(\epsilon\), so \(s_1\notin W_-\). Indeed, with the witness of Example~\ref{ex:safety} at \(s\), \(R\) gives \((1-\epsilon)2/5+\epsilon g<2/5\) for the hazard \(g<2/5\) at \(s\), and \(Q\) gives \(1/5\). A test that tolerated small leakage would put \(s_1\) in \(W_-\). The progress bound must be uniform over \(\X_-(s)\) because the team may let its progress tend to zero along the public history, as in Example~\ref{ex:safety}; pointwise positive progress can have summable probability.

\paragraph{Earlier work.}
For a team of one and \(t=0\), at states with \(m=1\), strict safety above \(0\) is safety with positive probability. In the Hide-or-Run game of \cite{dahk}, described after Proposition~\ref{prop:memory}, the live state has \(m=1\) and lies outside \(W_-\) (every product is locally optimal, Hide is tight with progress equal to the probability of Throw, and Run is tight only when that probability is zero), so Theorem~\ref{thm:safety} and Proposition~\ref{prop:memory} recover the classical fact that safety with positive probability may need infinite memory \cite{dahk}. Our test has the same nested \(\nu\mu\) form as the algorithm of de Alfaro, Henzinger and Kupferman for almost-sure reachability \cite{dahk}; we do not prove that, for a team of one, \(W_-\cap\{m=1\}\) coincides with the opponent's almost-sure set. The comparison with the characterisation of Asadi, Brice and Henzinger for one player \cite[Theorem~29]{abh} is in Section~\ref{sec:related}.

\section{Reachability at the value}\label{sec:reach}

\paragraph{Locally optimal products, tight replies and the predecessor.}
For \(s\in S\) let \(\X_+(s)=\{x\in\X(s):P_{sxb}r\ge r(s)\text{ for every }b\}\); it is nonempty since \(r=F_+r\) and the maximum is attained. A reply \(b\) is \emph{tight} at \((s,x)\), \(x\in\X_+(s)\), if \(P_{sxb}r=r(s)\); otherwise \(P_{sxb}r>r(s)\). Let \(D_+=T\cup\{s:r(s)=0\}\).

\begin{definition}[Ranked cores and the set \(W_+\)]\label{def:wplus}
A \emph{ranked core} is a set \(W\) with \(D_+\subseteq W\subseteq S\) together with a rank function \(\rho:W\to\{0,1,2,\ldots\}\) with \(\rho^{-1}(0)=D_+\), such that every \(s\in W\setminus D_+\) has a product \(x_s\in\X_+(s)\) for which every reply \(b\) tight at \((s,x_s)\) satisfies (i) \(P_{sx_sb}(S\setminus W)=0\) and (ii) \(P_{sx_sb}(\{s'\in W:\rho(s')<\rho(s)\})>0\). Replies that are not tight are unrestricted. For \(D_+\subseteq U\subseteq W\) let
\[
\begin{split}
 \Pre_+(W,U)=\bigl\{s\in W\setminus D_+:\ &\exists x\in\X_+(s)\ \forall b\in B(s):\\[2pt]
 &P_{sxb}r=r(s)\Rightarrow\bigl(P_{sxb}(S\setminus W)=0\text{ and }P_{sxb}(U)>0\bigr)\bigr\}.
\end{split}
\]
For fixed \(W\) let \(U_0=D_+\), \(U_{k+1}=U_k\cup\Pre_+(W,U_k)\), with limit \(A_+(W)\); let \(W_0=S\), \(W_{j+1}=A_+(W_j)\), with limit \(W_+\).
\end{definition}

Compared with \(\Pre_-\), the product is existential, the progress bound is pointwise, and only tight replies are restricted. The conditions are not purely combinatorial: whether a reply is tight depends on \(x\) through an equation. For a fixed support of \(x\) and a fixed set of tight replies the support conditions are finite, and the existence of \(x\in\X_+(s)\) realising them is a semialgebraic question (Section~\ref{sec:complexity}).

\begin{lemma}[Structure of \(W_+\)]\label{lem:wplus}
\(\Pre_+\) is monotone in both arguments, and \(W_+=\nu W.\,\mu U.\,(D_+\cup\Pre_+(W,U))\) is reached after at most \(|S|\) outer and \(|S|\) inner steps. \(W_+\), with rank the inner step at which a state enters \(A_+(W_+)\), is a ranked core, and every ranked core is contained in \(W_+\).
\end{lemma}

\begin{proof}
Monotonicity and the fixed-point statements are proved as in Lemma~\ref{lem:structure}. Since \(W_+=A_+(W_+)\), a state of rank \(k\ge1\) lies in \(\Pre_+(W_+,U_{k-1})\), and \(U_{k-1}\) is the set of states of rank below \(k\); so the witness product of the predecessor satisfies (i) and (ii). Let \((W,\rho)\) be a ranked core. By induction on \(k\), every state of \(W\) of rank at most \(k\) lies in the \(k\)-th inner set computed for \(W\): its witness \(x_s\) shows \(s\in\Pre_+(W,U_{k-1})\). Hence \(W\subseteq A_+(W)\), and by induction \(W\subseteq W_j\) for every \(j\): if \(W\subseteq W_j\), then \(W\subseteq A_+(W)\subseteq A_+(W_j)=W_{j+1}\).
\end{proof}

For a team policy \(\sigma\), Lemma~\ref{lem:onestep} gives the following for reachability. Let \(L(h)\) be the residual guarantee. If \(L(h)=r(s_h)\) and \(s_h\notin T\), then \(r(s_h)=L(h)\le\sum_{s'}P_{s_hx_hb}(s')L(hs')\le P_{s_hx_hb}r\) for every \(b\), so \(x_h\in\X_+(s_h)\); and for a tight \(b\) all these inequalities are equalities, so \(L(hs')=r(s')\) for every successor \(s'\) of positive probability, since \(L(hs')\le r(s')\) termwise. For a stationary product \(x\) the residual policies are \(x\) again, so the guarantee \(u(s)=\min_\tau\Pp^{x,\tau}_s(\Hit)\) satisfies \(u(s)=\min_bP_{sxb}u\) off \(T\). Against a stationary product the opponent faces a finite Markov decision process, and the minimal probability of reaching \(T\) is attained by a deterministic stationary strategy, simultaneously from all states \cite{puterman,bk}.

\begin{theorem}[Reachability at the value]\label{thm:reach}
\begin{enumerate}
\item[(a)] For \(s\in S\), some team policy \(\sigma\) attains the value, \(\min_\tau\Pp^{\sigma,\tau}_s(\Hit)=r(s)\), if and only if \(s\in W_+\).
\item[(b)] For every \(\epsilon>0\) there is one stationary product policy \(x\) with \(\min_\tau\Pp^{x,\tau}_s(\Hit)=r(s)\) for every \(s\in W_+\) and \(\min_\tau\Pp^{x,\tau}_s(\Hit)\ge r(s)-\epsilon\) for every \(s\).
\item[(c)] Weak reachability at \(t\) holds at \(s\) if \(t<r(s)\), fails if \(t>r(s)\), and at \(t=r(s)\) holds if and only if \(s\in W_+\). When it holds, a stationary product witnesses it.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a), attainment implies \(s\in W_+\).} Let \(A\) be the set of states from which some policy attains the value. \(D_+\subseteq A\): from \(T\) every policy reaches \(T\) at once, and where \(r=0\) every policy attains \(0\). Let \(s\in A\setminus D_+\) and let \(\sigma\) attain \(r(s)\). By the consequences of Lemma~\ref{lem:onestep} above, the product \(x\) of \(\sigma\) at \(s\) lies in \(\X_+(s)\), and after a tight reply every successor \(s'\) of positive probability has \(L(ss')=r(s')\), so the residual policy \(\sigma_{ss'}\) attains \(r(s')\) and \(s'\in A\). Thus every tight reply at \((s,x)\) satisfies \(P_{sxb}(S\setminus A)=0\).

Let \(U_\infty=A_+(A)\) be the limit of the inner iteration in \(A\), and suppose \(C=A\setminus U_\infty\) is nonempty. Fix \(s_0\in C\) and a policy \(\sigma\) that attains \(r(s_0)\). Define a deterministic opponent strategy. At a history \(h\) with \(s_h\in C\) and \(L(h)=r(s_h)\), the residual policy \(\sigma_h\) attains \(r(s_h)\), so, by the previous paragraph applied to \(\sigma_h\), \(x_h\in\X_+(s_h)\) and its tight replies stay in \(A\). Since \(s_h\notin\Pre_+(A,U_\infty)\), some reply \(b\) tight at \((s_h,x_h)\) fails ``\(P_{s_hx_hb}(S\setminus A)=0\) and \(P_{s_hx_hb}(U_\infty)>0\)''; as the first part holds, \(P_{s_hx_hb}(U_\infty)=0\), so all successors lie in \(C\). Let the opponent play this \(b\); at other histories it plays a fixed reply. By induction every history of positive probability stays in \(C\) and has \(L=r\). Since \(C\cap T=\emptyset\), \(\Pp^{\sigma,\tau}_{s_0}(\Hit)=0<r(s_0)\), because \(r>0\) off \(D_+\). This contradicts attainment. Hence \(A=A_+(A)\), so \(A\subseteq A_+(A)\) and, as in Lemma~\ref{lem:wplus}, \(A\subseteq W_+\).

\emph{(b), which also gives the converse in (a).} Let \(W=W_+\) with witness products \(x_s\) and ranks \(\rho\) from Lemma~\ref{lem:wplus}. Let \(g\) be the least value of \(P_{sx_sb}r-r(s)\) over the finitely many pairs of \(s\in W\setminus D_+\) and replies \(b\) that are not tight at \((s,x_s)\), and \(g=1\) if there are none; \(g>0\). Fix \(\delta\) with \(0<\delta<\min\{g,\epsilon\}\). By Lemma~\ref{lem:values}(d) there is a stationary product \(y\) whose guarantee \(u(s)=\min_\tau\Pp^{y,\tau}_s(\Hit)\) satisfies \(u\ge r-\delta\) everywhere; recall \(u(s)=\min_bP_{syb}u\) off \(T\). Let \(x(s)=x_s\) on \(W\setminus D_+\) and \(x(s)=y(s)\) elsewhere. Let \(w=r\) on \(W\) and \(w=u\) off \(W\). Then \(u\le w\le r\) and \(r-w\le\delta\). The drift \(P_{sx(s)b}w-w(s)\) is nonnegative for every \(s\notin T\) and every \(b\):
\begin{itemize}
\item \(s\in W\setminus D_+\), \(b\) tight at \((s,x_s)\): its successors lie in \(W\), so \(P_{sx_sb}w=P_{sx_sb}r=r(s)=w(s)\); the drift is zero.
\item \(s\in W\setminus D_+\), \(b\) not tight: \(P_{sx_sb}w\ge P_{sx_sb}r-\delta\ge r(s)+g-\delta>w(s)\); the drift is at least \(g-\delta>0\).
\item \(s\notin W\): \(P_{syb}w\ge P_{syb}u\ge u(s)=w(s)\).
\item \(s\in D_+\setminus T\): \(w(s)=r(s)=0\le P_{sx(s)b}w\).
\end{itemize}
Fix a deterministic stationary opponent strategy \(\tau^*\) that minimises the probability of \(\Hit\) against \(x\) from every state. Play is a finite Markov chain and \(w(S_j)\) is a bounded submartingale (\(w=1\) on the absorbing set \(T\)). Let \(K\) be a closed recurrent class not contained in \(T\), so \(K\cap T=\emptyset\), with invariant law \(\lambda\). Since \(\lambda\) is invariant, \(\sum_{s\in K}\lambda(s)(P_{sx(s)\tau^*(s)}w-w(s))=0\); all terms are nonnegative and \(\lambda>0\) on \(K\), so every drift vanishes on \(K\), \(w\) is harmonic on \(K\), and by the maximum principle on the irreducible class \(K\), \(w\) is constant on \(K\), say \(c_K\). If \(K\) meets \(D_+\), \(c_K=0\). Suppose \(K\) meets \(W\setminus D_+\) and \(K\cap D_+=\emptyset\). At a state of \(K\cap(W\setminus D_+)\) the drift is zero, so \(\tau^*\) is tight there, and its successors lie in \(W\setminus D_+\) again. Since \(K\) is irreducible, \(K\subseteq W\setminus D_+\). A state of \(K\) of least rank moves under its tight reply with positive probability to a state of lower rank, which lies in \(K\) because \(K\) is closed: a contradiction. Finally suppose \(K\subseteq S\setminus W\). There \(x=y\), so \(K\) is closed and avoids \(T\) under \((y,\tau^*)\) as well, and \(u\le\Pp^{y,\tau^*}(\Hit)=0\) on \(K\); thus \(c_K=0\). So \(w=0\) on every closed recurrent class not contained in \(T\). A finite chain enters a closed recurrent class almost surely, so \(w(S_j)\to\ind_\Hit\) almost surely, and bounded convergence gives \(\Pp^{x,\tau^*}_s(\Hit)=\lim_j\Ee\,w(S_j)\ge w(s)\). Since \(\tau^*\) is optimal for the opponent, \(x\) guarantees \(w(s)\), which is \(r(s)\) on \(W\) and at least \(r(s)-\delta>r(s)-\epsilon\) elsewhere; on \(W\) the guarantee cannot exceed \(r(s)\).

\emph{(c).} If \(t<r(s)\), Lemma~\ref{lem:values}(d) gives a stationary product with guarantee above \(t\). If \(t>r(s)\), every policy has an attained guarantee at most \(r(s)<t\), so some opponent gives probability below \(t\). At \(t=r(s)\), a witness is exactly a policy attaining the value, and (a) and (b) apply.
\end{proof}

\paragraph{Remarks and earlier work.}
For a team of one, \(\X(s)=\Delta(A(s))\), \(F_+\) is the one-step matrix-game value, and Theorem~\ref{thm:reach} is Theorem~28 of Bordais, Bouyer and Le Roux \cite{bbl}, with its Lemmas~25 and~27: their double fixed point is our outer and inner iteration, their tolerance is chosen below the least gap between the values of optimal and non-optimal actions, which is our \(g\), and their non-optimal replies may leave the region of optimal play, as our replies that are not tight may leave \(W_+\). One difference is harmless: their rank zero contains only the target, and states of value zero are treated afterwards. The case \(r(s)=1\), memoryless sufficiency for almost-sure reachability for teams, is due to Brice et al.\ \cite[Theorem~5]{randomise}. What is added here is the extension to products, which never uses convexity of \(\X(s)\), and the stitching with the actual guarantee \(u\) of a stationary policy. A fixed point of the frozen one-step operator of a policy that is not its least fixed point does not suffice outside the core (Example~\ref{ex:reach}); a strictly dominated valuation as in \cite[Lemma~27]{bbl} would also work. The condition \(\delta<g\) is sufficient, not necessary (Example~\ref{ex:reach}). In Example~\ref{ex:anti} the set \(\X_+(s)\) consists of three isolated products, of which only one is a rank witness, so the existential quantifier over \(\X_+(s)\) in \(\Pre_+\) matters.

\section{Complexity}\label{sec:complexity}

\paragraph{Classes and problems.}
ETR is the problem of deciding the truth of a sentence \(\exists z_1\cdots\exists z_k\,\varphi(z)\), where \(\varphi\) is a quantifier-free Boolean combination of atoms \(f(z)=0\), \(f(z)<0\), \(f(z)\le0\) with polynomials \(f\) with integer coefficients, written as formulas. \(\ER\) is the class of problems with a polynomial-time many-one reduction to ETR, and \(\PER\) the class of problems decided by a deterministic polynomial-time oracle machine with an oracle for ETR (equivalently, for any \(\ER\)-complete problem, since each query can be translated by the reduction). A conjunction or disjunction of existential sentences is equivalent to an existential sentence of the total size, and rational coefficients are allowed after clearing denominators. On explicit rational arenas (Section~\ref{sec:model}) we consider:
\begin{itemize}
\item STRICT-SAFETY: given an arena, \(T\), a state \(s_0\) and a rational \(t\in[0,1]\), does strict safety above \(t\) hold at \(s_0\)?
\item WEAK-SAFETY, STRICT-REACH, WEAK-REACH: the same for the other three threshold conditions.
\item IRATL-MC: given a finite set \(S\) of states, players \(1,\ldots,k\) with finite nonempty action sets \(A_i(s)\), the rational probabilities \(P(s,a;s')\) for every state \(s\), every action profile \(a\in\prod_{i=1}^kA_i(s)\) and every \(s'\), encoded as in Section~\ref{sec:model}, a labelling of the states by atomic propositions, a state and an IRATL formula (defined below), does the state satisfy the formula? For a coalition \(C\), the members of \(C\) form the team and the other players are merged into one opponent (Section~\ref{sec:model}); the table of the resulting arena is the given table.
\end{itemize}
For a product \(x\) at \(s\), \(P_{sxb}w=\sum_a\sum_{s'}\prod_ix_i(a_i)P(s,a,b;s')w(s')\) is a polynomial whose size is at most the number of team members times the size of the table, so every condition below that is written with \(P_{sxb}\) has polynomial size.

\begin{lemma}[A sufficiently small parameter; Bürgisser and Cucker]\label{lem:small}
Given an existential formula \(E(\delta)\) with one free real variable \(\delta\), one can compute in polynomial time an existential sentence that is true if and only if there is \(\delta'>0\) such that \(E(\delta)\) holds for every \(\delta\in(0,\delta')\). If \(E\) is monotone, that is, \(E(\delta)\) implies \(E(\delta'')\) whenever \(\delta''\ge\delta>0\), this sentence is true if and only if \(E(\delta)\) holds for every \(\delta>0\).
\end{lemma}

The first statement is the elimination of a leading quantifier ``for all sufficiently small \(\delta\)'' by Bürgisser and Cucker \cite[Theorem~9.2]{bc}; the special case of existential formulas was found independently by Schaefer and \v{S}tefankovi\v{c} \cite{ss}; both are recorded as Lemma~2.9 of the compendium of Schaefer, Cardinal and Miltzow \cite{compendium}. A related bound for formulas with several quantifier blocks is Lemma~10 of Jungeblut, Kleist and Miltzow \cite{jkm}. One proof (compare \cite[Lemma~10]{jkm}) shows that the truth of \(E(\delta)\) is constant on an interval \((0,2^{-2^{K}})\) with \(K\) polynomial in the length of \(E\), by the bit-size bounds of effective quantifier elimination, and evaluates \(E\) at \(2^{-2^{K+1}}\), which lies in that interval and is written in an existential sentence by \(K+1\) repeated squarings of \(1/2\). The second statement is immediate: if \(E\) holds on \((0,\delta')\) and is monotone, it holds for every \(\delta>0\). We quote this lemma and do not prove it.

\begin{theorem}[Strict safety is \(\ER\)-complete]\label{thm:safetycomplex}
STRICT-SAFETY is \(\ER\)-complete. Hardness holds for arenas with two team members, one opponent, one live state and two absorbing states, at the fixed threshold \(t=3/5\), on instances whose uniform safety value \(1-m(s_0)\) is exactly \(3/5\), and with transition probabilities whose numerators and denominators are bounded by a polynomial in the size of the source instance.
\end{theorem}

\begin{proof}
\emph{Membership.} Let \(c=1-t\). Consider the following existential formulas in the variables \(u(s)\in[0,1]\) (\(s\in S\)), \(x_i(s)(a)\ge0\) with \(\sum_ax_i(s)(a)=1\) (\(s\in S\), members \(i\), \(a\in A_i(s)\)), and \(e_{s,k}\) with \(e_{s,k}(e_{s,k}-1)=0\) (\(s\in S\), \(1\le k\le|S|\)):
\begin{itemize}
\item \(\mathrm{Sup}\): \(u(s)=1\) for \(s\in T\), and \(P_{sx(s)b}u\le u(s)\) for every \(s\notin T\) and \(b\in B(s)\);
\item \(\mathrm{Margin}\): \(\mathrm{Sup}\) and \(u(s_0)<c\);
\item \(E(\delta)\): \(\mathrm{Sup}\), \(u(s_0)\le c\), \(\sum_ke_{s,k}\le1\) for every \(s\), \(e_{s,k}=0\) for \(s\in T\), \(e_{s,k}=0\vee u(s)>0\) for every \(s,k\), \(\sum_ke_{s_0,k}=1\), and for every \(s\notin T\), \(k\) and \(b\in B(s)\),
\[
 e_{s,k}=0\ \vee\ P_{sx(s)b}u<u(s)\ \vee\ \sum_{s'}P_{sx(s)b}(s')\sum_{j<k}e_{s',j}>0\ \vee\ \sum_{s'}P_{sx(s)b}(s')e_{s',k}\ge1-\delta .
\]
\end{itemize}
The variables \(e_{s,k}\) describe disjoint \emph{bands} \(C_k=\{s:e_{s,k}=1\}\); the last two disjuncts concern the probabilities of the earlier bands \(E_k=C_1\cup\cdots\cup C_{k-1}\) and of \(C_k\). All formulas have polynomial size, and \(E(\delta)\) is monotone in \(\delta\). We claim that strict safety above \(t\) holds at \(s_0\) if and only if \(\mathrm{Margin}\) holds or \(E(\delta)\) holds for every \(\delta>0\). By Lemma~\ref{lem:small} the right side is one existential sentence, computable in polynomial time, which proves membership.

By Lemma~\ref{lem:values}(a), \(\mathrm{Sup}\) holds exactly for the supersolutions \(u\) of \(F_-\) (with minimising products as \(x\)), and \(m\) is the least supersolution; so \(\mathrm{Margin}\) holds if and only if \(m(s_0)<c\). If \(m(s_0)<c\), strict safety holds (Theorem~\ref{thm:safety}). If \(m(s_0)>c\), strict safety fails, \(\mathrm{Margin}\) fails, and \(E(\delta)\) fails for every \(\delta\), since \(u(s_0)\ge m(s_0)>c\). Let \(m(s_0)=c\); then \(\mathrm{Margin}\) fails, and we show that strict safety holds if and only if \(E(\delta)\) holds for every \(\delta>0\).

If strict safety holds, \(s_0\notin W_-\) (Theorem~\ref{thm:safety}). Take \(u=m\); take as bands the sets \(C_0,C_1,\ldots\) (at most \(|S|\) of them) of the proof of Theorem~\ref{thm:safety}, numbered from \(1\) in the same order; and, for a given \(\delta\), take \(x(s)=x_\delta(s)\) on the bands and \(x(s)\in\X_-(s)\) elsewhere. The bands avoid \(D\), so \(u=m>0\) on them, and \(s_0\) lies in one of them. Every product is locally optimal, so \(\mathrm{Sup}\) holds, and \(u(s_0)=c\). For a band state \(s\) and a reply \(b\): if \(b\) is not tight the second disjunct holds; if it is tight, the proof of Theorem~\ref{thm:safety} shows that the third or the fourth disjunct holds, because the earlier bands of \(C_j\) form \(S\setminus Y_j\). So \(E(\delta)\) holds.

Conversely let \(E(\delta)\) hold for every \(\delta>0\), with witnesses \(u_n,x_n,e_n\) for \(\delta=1/n\). Since \(u_n\) is a supersolution, \(m\le u_n\), and so \(u_n(s_0)=c=m(s_0)\). Passing to a subsequence we may assume that the bands \(C_k\) and the set \(I=\{s:u_n(s)=m(s)\}\) do not depend on \(n\); \(s_0\in I\). Let \(s\in I\setminus T\). For every \(b\), \(P_{sx_n(s)b}m\le P_{sx_n(s)b}u_n\le u_n(s)=m(s)\), so \(x_n(s)\in\X_-(s)\). If \(b\) is tight for \(m\) at \((s,x_n(s))\), then \(m(s)=P_{sx_n(s)b}m\le P_{sx_n(s)b}u_n\le u_n(s)=m(s)\), so \(P_{sx_n(s)b}(u_n-m)=0\); since \(u_n-m\ge0\), all successors of \(b\) lie in \(I\), and \(P_{sx_n(s)b}u_n=u_n(s)\). Let \(C'_k=C_k\cap I\) and \(E'_k=C'_1\cup\cdots\cup C'_{k-1}\). For \(s\in C'_k\) and \(b\) tight for \(m\) at \((s,x_n(s))\), the second disjunct fails, so \(P_{sx_n(s)b}(E_k)>0\) or \(P_{sx_n(s)b}(C_k)\ge1-1/n\); since the successors lie in \(I\), this says \(P_{sx_n(s)b}(E'_k)>0\) or \(P_{sx_n(s)b}(C'_k)\ge1-1/n\). The sets \(C'_k\) are disjoint, avoid \(T\), and have \(m=u_n>0\), so they avoid \(D\). Given \(\delta>0\), the product \(x_n(s)\) with \(1/n<\delta\) satisfies the hypothesis of Lemma~\ref{lem:bands} for the bands \(C'_1,C'_2,\ldots\). Since \(s_0\) lies in some \(C'_k\), Lemma~\ref{lem:bands} gives strict safety above \(1-m(s_0)=t\) at \(s_0\).

\emph{Hardness.} We reduce from ETR-INV, which is \(\ER\)-complete \cite[Definition~5 and Theorem~7 of arXiv v4]{artgallery}: given equations of the forms \(x_i=1\), \(x_i+x_j=x_l\) and \(x_ix_j=1\) in variables \(x_1,\ldots,x_N\), is there a solution with every \(x_i\in[1/2,2]\)? Let \(K=2N\), and let \(p,q\) range over the simplex \(\Delta_{N+1}\) on the coordinates \(0,1,\ldots,N\), where \(0\) is a slack coordinate. A bilinear form is given by a matrix \(G\) indexed by \(\{0,\ldots,N\}^2\), with value \(p^{\mathsf T}Gq\). Since \(\sum_ap_a=\sum_aq_a=1\), the constant \(\gamma\) is the form with all entries \(\gamma\), and \(p_i\) is the form with entries \([a=i]\) at \((a,a')\), where \([\cdot]\) is the indicator. Take the following forms:
\begin{itemize}
\item for \(x_i=1\): entries \(K[a=i]-1\), value \(Kp_i-1\);
\item for \(x_i+x_j=x_l\): entries \(K([a=i]+[a=j]-[a=l])\), value \(K(p_i+p_j-p_l)\);
\item for \(x_ix_j=1\): entries \(K^2[a=i][a'=j]-1\), value \(K^2p_iq_j-1\);
\item for each \(i\), the copy form with entries \([a=i]-[a'=i]\), value \(p_i-q_i\);
\item for each \(i\), the bounds with entries \(1/2-K[a=i]\) and \(K[a=i]-2\), values \(1/2-Kp_i\) and \(Kp_i-2\).
\end{itemize}
Each equation and each copy form \(G\) gives the two inequalities \(p^{\mathsf T}Gq\le0\) and \(p^{\mathsf T}(-G)q\le0\); each bound gives one. Let \(G_1,\ldots,G_R\) be the resulting matrices. If \(x\in[1/2,2]^N\) solves the instance, then \(p_i=q_i=x_i/K\) (\(i\ge1\)) and \(p_0=q_0=1-\sum_ix_i/K\ge0\) satisfy all \(R\) inequalities. Conversely, if \(p,q\in\Delta_{N+1}\) satisfy them, the copy forms give \(p_i=q_i\), and \(x_i=Kp_i\) lies in \([1/2,2]\) and solves the instance. So the instance is feasible if and only if some \(p,q\in\Delta_{N+1}\) satisfy \(p^{\mathsf T}G_\beta q\le0\) for \(\beta=1,\ldots,R\). The entries are rationals with numerators and denominators \(O(N^2)\).

The arena has a live state \(\ell\) and absorbing states \(\mathrm{bad}\in T\) and \(\mathrm{good}\notin T\). Let \(c=2/5\) and \(\eta=1/(5\max_{\beta,a,a'}|G_\beta(a,a')|)\). Member~1 has a quiet action \(\mathsf q\) and the active actions \(0,\ldots,N\); member~2 has the actions \(0,\ldots,N\). The opponent has the replies \(\mathsf A\), \(\mathsf B\) and \(\beta=1,\ldots,R\):
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
reply & member~1 quiet & member~1 plays \(a\), member~2 plays \(a'\)\\
\midrule
\(\mathsf A\) & stay at \(\ell\) & bad \(c\), good \(1-c\)\\
\(\mathsf B\) & bad \(c\), good \(1-c\) & good\\
\(\beta\) & stay at \(\ell\) & stay \(\frac12\), bad \(\frac c2+\eta G_\beta(a,a')\), good \(\frac12-\frac c2-\eta G_\beta(a,a')\)\\
\bottomrule
\end{tabular}
\end{center}
The last row is a distribution because \(|\eta G_\beta(a,a')|\le1/5=c/2\). The threshold is \(t=3/5\), that is, the hazard bound \(c\). The size is polynomial, and all numerators and denominators are polynomially bounded.

The team's behaviour at \(\ell\) is described by the probability \(y\) that member~1 is active, its conditional law \(\hat p\in\Delta_{N+1}\) over active actions, and member~2's law \(q\). For the potential \(V(\ell)=c\), \(V(\mathrm{bad})=1\), \(V(\mathrm{good})=0\), the expected change of \(V\) in one step from \(\ell\) is
\[
 \mathsf A:\ 0,\qquad \mathsf B:\ -cy,\qquad \beta:\ y\,\eta\,\hat p^{\mathsf T}G_\beta q,
\]
since under \(\beta\) an active pair \((a,a')\) contributes \(\frac12c+\frac c2+\eta G_\beta(a,a')-c=\eta G_\beta(a,a')\). The public history at \(\ell\) is \(\ell^{j+1}\) after \(j\) steps, so a team policy is a sequence \((y_j,\hat p_j,q_j)_{j\ge0}\).

\emph{The value is \(c\) on every instance.} Under the quiet product every reply gives \(P_{\ell xb}V\le c\), so \(V\) is a supersolution and \(m(\ell)\le c\). For any policy and any \(j\), the opponent strategy ``\(\mathsf A\) before step \(j\), \(\mathsf B\) at step \(j\)'' gives \(\Pp(\Hit)=c(1-S_j)+cS_j(1-y_j)=c(1-S_jy_j)\) with \(S_j=\prod_{i<j}(1-y_i)\); since \(\sum_jS_jy_j\le1\), \(S_jy_j\to0\), so the supremum is at least \(c\). Hence \(m(\ell)=c\), and the uniform safety value is \(3/5=t\).

\emph{Feasible instances give strict safety.} Let \(p,q\) satisfy all \(R\) inequalities, and let the team play \(y_j=2^{-j-2}\), \(\hat p_j=p\), \(q_j=q\). All drifts are at most zero, so \(V(S_j)\) is a supermartingale. Let \(\tau\) be deterministic. If \(\tau\) plays \(\mathsf B\) at some step \(j\) while play is at \(\ell\), which has positive probability, the drift there is \(-cy_j<0\), so \(\Pp(\Hit)\le\Ee V(S_\infty)<c\). Otherwise each step leaves \(\ell\) with probability at most \(y_j\), so play stays at \(\ell\) for ever with probability at least \(\prod_j(1-y_j)>0\); on that event \(V=c\) and \(\mathrm{bad}\) is not reached, so \(\Pp(\Hit)\le c-c\prod_j(1-y_j)<c\). Mixtures of deterministic opponents give averages.

\emph{Infeasible instances do not.} Let a policy be given. If \(y_j=0\) for every \(j\), the reply \(\mathsf B\) at the first step gives \(\Pp(\Hit)=c\). Otherwise let \(j\) be the first step with \(y_j>0\). Since the instance is infeasible, \(\hat p_j^{\mathsf T}G_\beta q_j>0\) for some \(\beta\). Let the opponent play \(\mathsf A\) before step \(j\) (play stays at \(\ell\)), \(\beta\) at step \(j\), and, if play is still at \(\ell\), a continuation that gives probability of \(\Hit\) at least \(m(\ell)-\epsilon=c-\epsilon\) against the residual policy (Lemma~\ref{lem:onestep}). Then \(\Pp(\Hit)\ge\Ee V(S_{j+1})-\epsilon\ge c+y_j\eta\hat p_j^{\mathsf T}G_\beta q_j-\epsilon\), which exceeds \(c\) for small \(\epsilon\).

So strict safety above \(3/5\) holds at \(\ell\) if and only if the instance is feasible.
\end{proof}

The hardness rests on independence. With shared randomness the team chooses a joint law \(z\) on the pairs \((a,a')\), every check becomes the linear inequality \(\sum_{a,a'}z_{aa'}G_\beta(a,a')\le0\), and the copy forms no longer force a product: the system becomes a linear program. In the two-player model of \cite{abh}, where past actions are observed, the strict strategy problem for games with one non-absorbing state is solvable in polynomial time \cite[Theorem~30]{abh}; our instances have one live state.

\begin{lemma}[Other threshold problems]\label{lem:others}
WEAK-SAFETY, STRICT-REACH and WEAK-REACH belong to \(\ER\).
\end{lemma}

\begin{proof}
\emph{WEAK-SAFETY.} By Lemma~\ref{lem:values}(a), weak safety at \(t\) holds at \(s_0\) if and only if \(m(s_0)\le1-t\), that is, if and only if the formula \(\mathrm{Sup}\) of the proof of Theorem~\ref{thm:safetycomplex} holds together with \(u(s_0)\le1-t\).

\emph{Reachability.} By Lemma~\ref{lem:values}(b),(d) and Theorem~\ref{thm:reach}(c), strict (weak) reachability at \(t\) holds at \(s_0\) if and only if some stationary product \(x\) has guarantee \(\min_\tau\Pp^{x,\tau}_{s_0}(\Hit)>t\) (\(\ge t\)). For strict reachability this is also Theorems~1 and~3 of \cite{randomise}. We show that ``\(x\) guarantees at least \(w(s_0)\)'' has the following certificate: a vector \(w\in[0,1]^S\) with \(w=1\) on \(T\) and \(P_{sxb}w\ge w(s)\) for every \(s\notin T\) and \(b\), and a rank function \(\rho\) into \(\{0,\ldots,|S|\}\) with \(\rho=0\) exactly on \(T\cup\{w=0\}\), such that every \(b\) with \(P_{sxb}w=w(s)\) at a state \(s\notin T\) with \(w(s)>0\) satisfies \(P_{sxb}(\{\rho<\rho(s)\})>0\). The existential formula guesses \(x\), \(w\) and Boolean variables for the ranks, and adds \(w(s_0)>t\) (or \(w(s_0)\ge t\)); its size is polynomial.

Soundness. Fix a deterministic stationary opponent strategy \(\tau^*\) that is optimal against \(x\) \cite{puterman,bk}. The drifts of \(w\) are nonnegative, so \(w(S_j)\) is a bounded submartingale. On a closed recurrent class \(K\) with \(K\cap T=\emptyset\) the invariant law forces all drifts to vanish, so \(w\) is harmonic and hence constant on \(K\). If the constant were positive, a state of \(K\) of least rank would move with positive probability to a state of lower rank, which lies in \(K\) and has \(w>0\), hence positive rank: a contradiction. So \(w=0\) on such classes, \(w(S_j)\to\ind_\Hit\) almost surely, and \(\Pp^{x,\tau^*}_{s_0}(\Hit)\ge w(s_0)\); since \(\tau^*\) is optimal, \(x\) guarantees \(w(s_0)\).

Completeness. Let \(w=u_x\) be the guarantee of \(x\); it satisfies \(u_x=1\) on \(T\) and \(u_x(s)=\min_bP_{sxb}u_x\) off \(T\) (Section~\ref{sec:reach}). Let \(U_0=T\cup\{u_x=0\}\), and let \(U_{k+1}\) add to \(U_k\) the states \(s\notin T\) with \(u_x(s)>0\) at which every \(u_x\)-tight reply has \(P_{sxb}(U_k)>0\). If some state with \(u_x>0\) were never added, let \(C\) be the set of such states; every \(s\in C\) has a tight reply \(b_s\) with all successors in \(C\), and the stationary opponent playing \(b_s\) on \(C\) keeps play in \(C\), which avoids \(T\), for ever, so \(u_x=0\) on \(C\): a contradiction. The stage of entry is a rank function as required.
\end{proof}

\begin{corollary}[Non-strict thresholds]\label{cor:weak}
WEAK-SAFETY and WEAK-REACH are \(\ER\)-complete, already for two team members, one live state and threshold \(1/2\).
\end{corollary}

\begin{proof}
Membership is Lemma~\ref{lem:others}. For hardness take the forms \(G_1,\ldots,G_R\) and \(\eta\) of the proof of Theorem~\ref{thm:safetycomplex}. At a state \(s_0\) both members choose actions in \(\{0,\ldots,N\}\) and the opponent chooses a form \(\beta\); the pair \((a,a')\) leads to an absorbing state \(\mathrm{win}\) with probability \(\frac12-\eta G_\beta(a,a')\) and to an absorbing state \(\mathrm{lose}\) otherwise. Play is absorbed after one step, so a team policy is a pair \((p,q)\), and the probability of reaching \(\mathrm{win}\) is \(\frac12-\eta\,p^{\mathsf T}G_\beta q\). Weak reachability of \(\{\mathrm{win}\}\) at \(1/2\), and weak safety at \(1/2\) for the target set \(\{\mathrm{lose}\}\), each hold if and only if some \((p,q)\) satisfies all \(R\) inequalities, that is, if and only if the ETR-INV instance is feasible.
\end{proof}

This one-step hardness is known: it is the non-strict one-shot threshold for two independently randomising team members, shown \(\ER\)-hard by Hansen \cite{hansen} (for the minmax value of three-player games) and by Brice, Henzinger and Thejaswini \cite[Lemma~5.7 of v1, Lemma~24 of v2]{dicey}, whose reduction uses the same two simplex copies, with opponent actions that force the copies to agree and one opponent action per inequality. What Theorem~\ref{thm:safetycomplex} adds is the reduction of such a one-shot system to strict safety exactly at the value, by the quiet action and the summable activation. Brice et al.\ note the non-strict result of \cite{dicey} themselves, just before their Theorem~4 \cite{randomise}.

\subsection*{The full logic}

\paragraph{IRATL.}
We use the logic of \cite[Section~6, Definition~2]{randomise}. State formulas and path formulas are
\[
 \varphi::=q\mid\neg\varphi\mid\varphi\vee\varphi\mid\langle\!\langle C\rangle\!\rangle^{\mathfrak r}_{\mathfrak w}\theta,\qquad \theta::=\bigcirc\varphi\mid\Box\varphi\mid\varphi\,\mathsf U\,\varphi,
\]
where \(q\) is an atomic proposition, \(C\) a set of players, \(\mathfrak r\in\{\mathrm{sh},\mathrm{ind}\}\) and \(\mathfrak w\in\{\mathrm{sure},\mathrm{almost},\mathrm{limit}\}\cup\{>t,\ \ge t:t\in[0,1)\}\), with rational \(t\) in the input. The formula \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{>t}\theta\) holds at \(s\) if there is a profile of behavioural strategies of the members of \(C\), on state histories, such that for every profile of the other players the probability of the set of plays from \(s\) that satisfy \(\theta\) is \(>t\); \(\ge t\), sure (every play), almost (probability one) and limit (for every \(\epsilon>0\) a profile with probability at least \(1-\epsilon\)) are analogous; with \(\mathrm{sh}\) the members of \(C\) share randomness, that is, \(C\) acts as one player whose actions are the joint actions. By \emph{full quantitative IRATL} we mean the whole logic, including the operators \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\mathrm{limit}}\), \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\ge t}\) and \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{>t}\Box\), which are excluded from the decidable fragment of \cite[Theorem~7]{randomise}. \emph{Weak quantitative next} is \(\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\ge t}\bigcirc\).

\paragraph{A sequential feasibility problem.}
SEQ-QF is the following problem. The input is a list of systems \(Q_1,\ldots,Q_n\); the system \(Q_i\) is given by the number \(k_i\) in unary, each polynomial equation by its coefficients on the monomials \(1\), \(z_l\) and \(z_lz_{l'}\) (rationals in binary), and each bit copy by the pair \((l,j)\). The system \(Q_i\) has real variables \(z^{(i)}=(z_1,\ldots,z_{k_i})\) and consists of equations of two kinds: polynomial equations \(f(z^{(i)})=0\) of degree at most two with rational coefficients, and \emph{bit copies} \(z_l=b_j\) with \(j<i\). Define \(b_i\in\{0,1\}\) by induction: \(b_i=1\) if and only if \(Q_i\), with \(b_1,\ldots,b_{i-1}\) substituted, has a solution \(z^{(i)}\in[0,1]^{k_i}\). The question is whether \(b_n=1\). This is the analogue for \(\ER\) of the problem SNSAT of Laroussinie, Markey and Schnoebelen \cite{lms}, which the follow-up \cite{limitsure} uses for its \(\mathrm P^{\mathrm{NP}}\) lower bound.

\begin{lemma}[SEQ-QF is \(\PER\)-complete]\label{lem:seq}
SEQ-QF is \(\PER\)-complete under polynomial-time many-one reductions.
\end{lemma}

\begin{proof}
\emph{Membership.} Compute \(b_1,\ldots,b_n\) in order; each \(b_i\) is the answer to one ETR query of polynomial size (the system with the earlier bits substituted and the box constraints).

\emph{Hardness.} Let \(\mathcal L\in\PER\). Since ETR-INV is \(\ER\)-complete, \(\mathcal L\) is decided by a deterministic oracle machine \(\mathcal M\) with an oracle for ETR-INV that runs in time \(p(|w|)\) for a polynomial \(p\): each ETR query is replaced inside the machine by its polynomial-time reduction to ETR-INV. Fix an input \(w\). The machine makes at most \(n_0=p(|w|)\) queries, each of length at most \(p(|w|)\), so each query has at most \(V=p(|w|)\) variables and \(Z=p(|w|)\) equations.

\emph{Query format.} We write an ETR-INV query in a fixed format with \(Z\) slots. Slot \(\zeta\) has four type bits \(t^0_\zeta,t^1_\zeta,t^+_\zeta,t^\times_\zeta\), exactly one equal to one (empty, \(x=1\), \(x+y=z\), \(x\cdot y=1\)), and three one-hot vectors \(d^{\zeta,1},d^{\zeta,2},d^{\zeta,3}\in\{0,1\}^V\) that name the variables, after the at most \(V\) variables that occur in the query have been renamed \(x_1,\ldots,x_V\) in order of first occurrence; renaming does not change feasibility. Let \(\mathcal M'\) be the deterministic polynomial-time machine that, given \(w\) and bits \(a_1,\ldots,a_{i-1}\), simulates \(\mathcal M\) on \(w\), using \(a_j\) as the answer to the \(j\)-th query, until the \(i\)-th query, and outputs that query in the fixed format. If the query string is not a well-formed ETR-INV instance, \(\mathcal M'\) outputs the fixed infeasible query with slot~1 ``\(x_1=1\)'', slot~2 ``\(x_1+x_1=x_1\)'' (which forces \(x_1=0\)) and all other slots empty; a malformed string is not in ETR-INV, so the oracle answers ``no'' to it, as to the fixed query. If \(\mathcal M\) halts before its \(i\)-th query, \(\mathcal M'\) outputs the query with all slots empty. By the standard simulation of polynomial-time machines by circuits (as in the proof of the Cook--Levin theorem), for each \(i\le n_0\) one can compute, in time polynomial in \(|w|\), a Boolean circuit \(\Gamma_i\) of polynomial size that computes the output of \(\mathcal M'\) on \(w\) from \((a_1,\ldots,a_{i-1})\), and a circuit \(\Gamma_{\mathrm{acc}}\) that computes from \((a_1,\ldots,a_{n_0})\) whether \(\mathcal M\) accepts \(w\) when the \(j\)-th answer is \(a_j\).

\emph{The systems.} For \(i\le n_0\) the system \(Q_i\) has the following variables: a variable \(g\) for every gate of \(\Gamma_i\); variables \(z_1,\ldots,z_V\); and variables \(y_{\zeta,1},y_{\zeta,2},y_{\zeta,3},v_\zeta\) for every slot \(\zeta\). Its equations are:
\begin{itemize}
\item \(g(1-g)=0\) for every gate; \(g=b_j\) (a bit copy) for the input gate that carries \(a_j\); \(g=\epsilon\) for a constant gate with value \(\epsilon\in\{0,1\}\) (the bits of \(w\) are constants of the circuit, and \(\Gamma_1\) has no other inputs); and \(g=1-g'\), \(g=g'g''\), \(g=g'+g''-g'g''\) for NOT, AND and OR gates with inputs \(g',g''\);
\item \(y_{\zeta,\iota}=\sum_{\nu=1}^Vd^{\zeta,\iota}_\nu z_\nu\) for \(\iota=1,2,3\), where \(d^{\zeta,\iota}_\nu\) now denotes the variable of the output gate of \(\Gamma_i\) for that bit, and \(v_\zeta=y_{\zeta,1}y_{\zeta,2}\);
\item with \(X(y)=\frac12+\frac32y\), which maps \([0,1]\) onto the box \([1/2,2]\) of ETR-INV, and with \(t^\bullet_\zeta\) the variables of the output gates for the type bits: \(t^1_\zeta\bigl(X(y_{\zeta,1})-1\bigr)=0\), \(t^+_\zeta\bigl(X(y_{\zeta,1})+X(y_{\zeta,2})-X(y_{\zeta,3})\bigr)=0\), and \(t^\times_\zeta\bigl(\frac14+\frac34(y_{\zeta,1}+y_{\zeta,2})+\frac94v_\zeta-1\bigr)=0\), the last because \(X(y_1)X(y_2)=\frac14+\frac34(y_1+y_2)+\frac94y_1y_2\).
\end{itemize}
All equations have degree at most two. The system \(Q_{n_0+1}\) consists of the gate equations of \(\Gamma_{\mathrm{acc}}\), its bit copies, and the equation \(o=1\) for its output gate \(o\). Let \(n=n_0+1\).

\emph{Correctness.} Let \(a_1,a_2,\ldots\) be the answers of the oracle in the run of \(\mathcal M\) on \(w\), and put \(a_i=1\) for indices beyond the last query. We show \(b_i=a_i\) for \(i\le n_0\) by induction. Suppose \(b_j=a_j\) for \(j<i\). In any solution of \(Q_i\) the gate equations force each gate variable to the value of that gate on the input \((a_1,\ldots,a_{i-1})\): the inputs are copies of the bits, and each gate equation determines the output from inputs in \(\{0,1\}\). So the type and selector variables equal the bits of the \(i\)-th query \(\Phi_i\) in the fixed format, which has one-hot selectors. Then \(y_{\zeta,\iota}=z_\nu\) for the named variable \(\nu\), \(v_\zeta=y_{\zeta,1}y_{\zeta,2}\), and the slot equations say exactly that the point \((X(z_\nu))_\nu\in[1/2,2]^V\) satisfies the equations of \(\Phi_i\); empty slots impose nothing, and unused variables are free. Conversely, a solution of \(\Phi_i\) in \([1/2,2]^V\) gives a solution of \(Q_i\) with these gate values and with \(z\), \(y\) and \(v\) in \([0,1]\). Hence \(Q_i\) has a solution in \([0,1]\) if and only if \(\Phi_i\) is feasible, that is, \(b_i=a_i\). (If \(\mathcal M\) makes fewer than \(i\) queries, \(\Phi_i\) is empty and \(b_i=1=a_i\); the later circuits do not use this bit, since they simulate \(\mathcal M\).) Finally \(b_n=1\) if and only if \(\Gamma_{\mathrm{acc}}\) outputs one on the true answers, that is, if and only if \(\mathcal M\) accepts \(w\). All systems are computed in time polynomial in \(|w|\).
\end{proof}

\begin{theorem}[Full quantitative model checking]\label{thm:logic}
IRATL-MC for full quantitative IRATL on explicit rational arenas is \(\PER\)-complete. Hardness holds for three players, one fixed coalition of two, the fixed threshold \(1/2\), and formulas built from one atom, negation and weak quantitative next only. For every fixed arena there is an algorithm whose running time is polynomial in the length of the formula and the bit length of its thresholds.
\end{theorem}

\begin{proof}
\emph{Upper bound.} Evaluate the subformulas bottom-up, computing for each its set of satisfying states. Atoms and Boolean connectives are immediate. Consider \(\psi=\langle\!\langle C\rangle\!\rangle^{\mathfrak r}_{\mathfrak w}\theta\), where the truth sets of the subformulas of \(\theta\) are known, and a state \(s\). The players outside \(C\) are merged into one opponent (Section~\ref{sec:model}). For \(\mathfrak r=\mathrm{sh}\) the coalition is one player whose actions are the joint actions of \(C\), which are listed in the table, so the tests below apply with a team of one; for \(\mathfrak r=\mathrm{ind}\) the members of \(C\) form the team.
\begin{itemize}
\item \(\theta=\bigcirc\varphi\): the satisfaction probability is \(P_{sxb}(\mathrm{Sat}(\varphi))\) for the product \(x\) played at the first step, also when \(s\) has a self-loop. ``\(>t\)'' and ``\(\ge t\)'' are the existential sentences \(\exists x\in\X(s)\bigwedge_bP_{sxb}(\mathrm{Sat}(\varphi))>t\) (\(\ge t\)); ``sure'', ``almost'' and ``limit'' are each equivalent to ``\(\ge1\)'', since the maximum over \(x\) of the minimum over \(b\) is attained and a probability one event has full support.
\item \(\theta=\varphi_1\,\mathsf U\,\varphi_2\): make the states of \(\mathrm{Sat}(\varphi_2)\) absorbing targets and the states outside \(\mathrm{Sat}(\varphi_1)\cup\mathrm{Sat}(\varphi_2)\) absorbing failures. ``\(>t\)'' and ``\(\ge t\)'' are STRICT-REACH and WEAK-REACH, in \(\ER\) by Lemma~\ref{lem:others}.
\item \(\theta=\Box\varphi\): make the states outside \(\mathrm{Sat}(\varphi)\) absorbing and take them as \(T\). ``\(>t\)'' and ``\(\ge t\)'' are STRICT-SAFETY and WEAK-SAFETY, in \(\ER\) by Theorem~\ref{thm:safetycomplex} and Lemma~\ref{lem:others}.
\item ``sure'', ``almost'' and ``limit'' for \(\mathsf U\) and \(\Box\) are decided by the procedures of \cite{randomise,limitsure}, which give model checking of qualitative IRATL in \(\mathrm P^{\mathrm{NP}}\) \cite{limitsure}; since \(\mathrm{NP}\subseteq\ER\), every NP query is one \(\ER\) query.
\end{itemize}
There are at most \(|S|\) times the length of the formula such tests, each in polynomial time with an \(\ER\) oracle, so IRATL-MC is in \(\PER\).

\emph{Fixed arena.} For a fixed arena there are finitely many modified arenas (one for each choice of truth sets), so each quantity that the tests compare with \(t\) (the one-step values \(\max_x\min_bP_{sxb}(\mathrm{Sat}(\varphi))\) and the values \(m\) and \(r\) of the modified arenas) ranges over a finite table that depends only on the arena, and so does each Boolean answer (membership in \(W_-\) and \(W_+\), and the qualitative answers). Each such quantity is defined by a first-order formula over the reals with rational coefficients, so it is a real algebraic number by quantifier elimination \cite{renegar}, given by a fixed polynomial and a fixed isolating interval with rational endpoints. Comparing it with a rational \(t\) of bit length \(L\) needs the sign of a fixed polynomial at \(t\) and comparisons with the endpoints, which takes time polynomial in \(L\). Then ``\(>t\)'' for \(\Box\) holds if and only if \(1-m(s)>t\), or \(1-m(s)=t\) and \(s\notin W_-\) (Theorem~\ref{thm:safety}); ``\(\ge t\)'' for \(\Box\) if and only if \(1-m(s)\ge t\); ``\(>t\)'' for \(\mathsf U\) if and only if \(r(s)>t\); and ``\(\ge t\)'' for \(\mathsf U\) if and only if \(r(s)>t\), or \(r(s)=t\) and \(s\in W_+\) (Theorem~\ref{thm:reach}). The constants of this algorithm depend on the arena.

\emph{Lower bound.} We reduce SEQ-QF (Lemma~\ref{lem:seq}). Let \(Q_1,\ldots,Q_n\) be given. The arena has states \(T_0,F_0\) and \(s_i^+,s_i^-\) for \(i=1,\ldots,n\); the atom \(\mathsf{at}\) holds only at \(T_0\). There are three players: team members \(1,2\), forming the coalition \(C\), and an opponent. At every state other than the states \(s_i^-\) all players have a single action; \(T_0\) moves to \(F_0\), \(F_0\) to \(T_0\), and \(s_i^+\) to \(s_i^-\). Let \(\Phi_0=\mathsf{at}\) and \(\Phi_{k+1}=\neg\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\ge1/2}\bigcirc\Phi_k\); \(\Phi_{k+1}\) contains one copy of \(\Phi_k\), so its length is \(O(k)\). By induction on \(k\), \(T_0\) satisfies every \(\Phi_k\) and \(F_0\) none, because \(T_0\models\Phi_{k+1}\) if and only if \(F_0\not\models\Phi_k\), and \(F_0\models\Phi_{k+1}\) if and only if \(T_0\not\models\Phi_k\). Also \(s_i^+\models\Phi_{k+1}\) if and only if \(s_i^-\not\models\Phi_k\).

At \(s_i^-\) let \(Q_i\) have the variables \(z_1,\ldots,z_\kappa\), \(\kappa=k_i\). Both members choose actions in \(\{0,1,\ldots,\kappa\}\), with \(0\) a slack coordinate; let \(p\) and \(q\) be their laws, and read \(z_l=\kappa p_l\). Each opponent reply \(\beta\) is a \emph{check}, given by a matrix \(H_\beta\) on \(\{0,\ldots,\kappa\}^2\) and possibly a register state \(R_\beta\in\{s_j^+,s_j^-:j<i\}\): at the pair \((a,a')\) the next state is \(T_0\) with probability \(\frac12+\eta H_\beta(a,a')\), \(R_\beta\) with probability \(\eta\) if there is a register, and \(F_0\) otherwise. The probability that the next state satisfies \(\Phi_k\) is then \(\frac12+\eta\,p^{\mathsf T}H_\beta q+\eta[R_\beta\models\Phi_k]\). The checks are:
\begin{itemize}
\item for each equation \(f=0\) of degree at most two, \(f(z)=\gamma+\sum_l\gamma_lz_l+\sum_{l,l'}\gamma_{ll'}z_lz_{l'}\), the matrices \(H_f\) and \(-H_f\), where \(H_f(a,a')=\gamma+\kappa\gamma_a[a\ge1]+\kappa^2\gamma_{aa'}[a\ge1][a'\ge1]\), so that \(p^{\mathsf T}H_fq=f(z)\) when \(q_l=p_l\) for \(l\ge1\); no register;
\item for each \(l\), the copy matrices \(\pm([a=l]-[a'=l])\), with values \(\pm(p_l-q_l)\), and the bound \(1-\kappa[a=l]\), with value \(1-z_l\); no register;
\item for each bit copy \(z_l=b_j\), the check \(H=-\kappa[a=l]\) with register \(s_j^+\) and the check \(H=\kappa[a=l]-1\) with register \(s_j^-\);
\item the zero check \(H=0\) without register, which succeeds with probability exactly \(1/2\); it keeps the set of replies nonempty when \(Q_i\) has neither variables nor equations.
\end{itemize}
Let \(\eta=1/(4(1+\max_{\beta,a,a'}|H_\beta(a,a')|))\); then every row is a distribution. Suppose that at level \(k\) the registers are correct: for all \(j<i\), \(s_j^+\models\Phi_k\) if and only if \(b_j=1\), and \(s_j^-\models\Phi_k\) if and only if \(b_j=0\). Then the two bit-copy checks succeed with probabilities \(\frac12+\eta(b_j-z_l)\) and \(\frac12+\eta(z_l-1)+\eta(1-b_j)=\frac12+\eta(z_l-b_j)\), so both are at least \(1/2\) if and only if \(z_l=b_j\). The other checks are at least \(1/2\) if and only if \(f(z)=0\), \(p_l=q_l\) and \(z_l\le1\), respectively. A one-step team strategy at \(s_i^-\) is a product \((p,q)\), and the success probability is linear in the opponent's mixed action, so it suffices to consider pure replies. If \(Q_i\) has a solution \(z\in[0,1]^\kappa\), then \(p_l=q_l=z_l/\kappa\) and \(p_0=q_0=1-\sum_lz_l/\kappa\ge0\) pass all checks. Conversely, if \((p,q)\) passes all checks, \(z_l=\kappa p_l\) lies in \([0,1]\) and solves \(Q_i\). Hence, under correct registers at level \(k\), \(s_i^-\models\langle\!\langle C\rangle\!\rangle^{\mathrm{ind}}_{\ge1/2}\bigcirc\Phi_k\) if and only if \(b_i=1\); that is, \(s_i^-\models\Phi_{k+1}\) if and only if \(b_i=0\).

We show by induction on \(i\) that \(s_i^-\models\Phi_k\iff b_i=0\) for all \(k\ge2i-1\), and \(s_i^+\models\Phi_k\iff b_i=1\) for all \(k\ge2i\). Let \(k+1\ge2i-1\). For \(j<i\) we have \(k\ge2i-2\ge2j\), so by the induction hypothesis the registers \(s_j^\pm\) are correct at level \(k\), and the previous paragraph gives the claim for \(s_i^-\) at level \(k+1\). For \(s_i^+\) at a level \(k+1\ge2i\): \(s_i^+\models\Phi_{k+1}\iff s_i^-\not\models\Phi_k\iff b_i=1\), since \(k\ge2i-1\). Hence \(s_n^+\models\Phi_{2n}\) if and only if \(b_n=1\). The arena and the formula have size polynomial in the input, the coalition is fixed, the threshold is \(1/2\), and only one atom, negation and weak quantitative next occur.
\end{proof}

The construction follows the registers \(s_i^\pm\), the swapping constants and the formulas \(\Phi_k\), queried as \(s_n^+\models\Phi_{2n}\), of the follow-up \cite[Appendix~D]{limitsure}, with a one-step quantitative check at \(s_i^-\) in place of its qualitative gadget. The one-step test at \(s_i^-\), with all its checks together, is a one-shot non-strict threshold for a two-member team, a problem that is \(\ER\)-hard by itself \cite{hansen,dicey}. The reduction of Theorem~\ref{thm:safetycomplex} uses rationals with polynomially bounded numerators and denominators. So does the composition of Lemma~\ref{lem:seq} with the reduction above, since the systems built in the proof of Lemma~\ref{lem:seq} have polynomially many variables and coefficients from a fixed finite set of rationals (with denominators dividing \(4\)). Hence both hardness results hold also when probabilities are written in unary.

\section{Three exact examples}\label{sec:examples}

In the tables, ``bad~\(2/5\), good~\(3/5\)'' is the distribution of the next state, and ``stay'' means a return to the same live state. All numbers below are exact.

\begin{example}[Strict safety at the value without a uniform margin]\label{ex:safety}
States: live states \(s\) and \(f\), absorbing \(\mathrm{bad}\in T\) and \(\mathrm{good}\). Two team members choose \(X\) or \(Y\); the opponent chooses \(\mathsf A\) or \(\mathsf B\).
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
state & reply & team tuple \(XX\) & tuples \(XY\), \(YX\), \(YY\)\\
\midrule
\(s\) & \(\mathsf A\) & bad \(2/5\), good \(3/5\) & stay\\
\(s\) & \(\mathsf B\) & good & bad \(2/5\), good \(3/5\)\\
\(f\) & \(\mathsf A\) & bad \(2/5\), good \(3/5\) & stay\\
\(f\) & \(\mathsf B\) & bad \(2/5\), good \(3/5\) & bad \(2/5\), good \(3/5\)\\
\bottomrule
\end{tabular}
\end{center}
Every row depends on the tuple only through whether it is \(XX\), so a product enters only through \(\pi=\Pr(XX)=\alpha\gamma\), where \(\alpha,\gamma\) are the members' probabilities of \(X\); \(\pi\) ranges over \([0,1]\). The example therefore does not use independent randomisation: it is effectively a two-player game of the Hide-or-Run type \cite{dahk}, in which one player chooses whether the team plays \(XX\). The place where independence matters is the hardness gadget of Theorem~\ref{thm:safetycomplex}; the game after this example shows a team effect for strict safety at the value, and Example~\ref{ex:anti} below one for reachability.

\emph{Hazard values.} \(m(s)=m(f)=2/5\). The vector \(w=(2/5,2/5)\) on \((s,f)\) is a supersolution: at \(s\), \(\mathsf A\) gives \(\frac25\pi+(1-\pi)\frac25=\frac25\) and \(\mathsf B\) gives \((1-\pi)\frac25\le\frac25\); at \(f\) both replies give \(2/5\). So \(m\le2/5\) (Lemma~\ref{lem:values}). At \(f\) the reply \(\mathsf B\) at the first step gives exactly \(2/5\) against every policy. At \(s\) the public history is \(s^{j+1}\) after \(j\) steps, so a policy gives a sequence \(\pi_j\); with \(S_j=\prod_{i<j}(1-\pi_i)\), the opponent ``\(\mathsf A\) before step \(j\), \(\mathsf B\) at step \(j\)'' gives
\[
 \Pp(\Hit)=\tfrac25(1-S_j)+\tfrac25S_j(1-\pi_j)=\tfrac25(1-S_j\pi_j),
\]
and \(S_j\pi_j\to0\) because \(\sum_jS_j\pi_j\le1\). So \(m(s)=2/5\), and the uniform safety value at both states is \(3/5\).

\emph{Strict safety above \(3/5\) at \(s\).} Let both members play \(X\) with probability \(2^{-j-1}\) at step \(j\), so \(\pi_j=4^{-j-1}\). A deterministic opponent on the single live history is either ``\(\mathsf A\) before step \(j\), \(\mathsf B\) at step \(j\)'', with \(\Pp(\Hit)=\frac25(1-S_j\pi_j)<\frac25\), or ``\(\mathsf A\) for ever'', with \(\Pp(\Hit)=\frac25(1-S_\infty)<\frac25\), where \(S_\infty=\prod_j(1-4^{-j-1})>0\). Mixed opponents give averages. So the safety probability is strictly above \(3/5\) against every opponent, while the supremum of \(\Pp(\Hit)\) over opponents is \(2/5\): there is no uniform margin. By Proposition~\ref{prop:memory} no policy with finite public memory does this.

\emph{The rank test.} At \(s\), every product is locally optimal; \(\mathsf A\) is tight for every \(\pi\), with progress \(\pi\) into \(D=\{\mathrm{bad},\mathrm{good}\}\); \(\mathsf B\) gives \(\frac25(1-\pi)\) and is tight only at \(\pi=0\). The best progress of an admissible tight reply is \(\pi\) for \(\pi>0\) and \(1\) for \(\pi=0\), whose infimum over products is \(0\); so no uniform \(d\) exists and \(s\notin\Pre_-(S,D)\). At \(f\), \(\mathsf B\) is tight for every product, leaves no set containing \(D\), and has progress \(1\). Hence \(A_-(S)=D\cup\{f\}=A_-(D\cup\{f\})\), and \(W_-=\{\mathrm{bad},\mathrm{good},f\}\). Theorem~\ref{thm:safety} gives: strict safety above \(3/5\) holds at \(s\) and fails at \(f\), as found directly. Weak safety at \(3/5\) holds at both states, by the stationary product with \(\pi=0\).
\end{example}

\paragraph{A team effect for strict safety at the value.}
Take one live state \(s\), absorbing \(\mathrm{bad}\in T\) and \(\mathrm{good}\), two team members who choose \(X\) or \(Y\), and an opponent who chooses \(\mathsf A\) or \(\mathsf B\):
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
team tuple & reply \(\mathsf A\) & reply \(\mathsf B\)\\
\midrule
\(XY\) & bad \(2/5\), good \(3/5\) & good\\
\(YX\) & stay & bad \(2/5\), good \(3/5\)\\
\(XX\), \(YY\) & bad & bad\\
\bottomrule
\end{tabular}
\end{center}
Let the team's law put probability \(\xi\) on \(XY\), \(\zeta\) on \(YX\) and \(1-\xi-\zeta\) on \(\{XX,YY\}\). For \(w(s)=v\), \(\mathsf A\) gives \(\frac25\xi+v\zeta+(1-\xi-\zeta)\) and \(\mathsf B\) gives \(\frac25\zeta+(1-\xi-\zeta)\). At \(v=2/5\) the tuple \(XY\) gives \(2/5\) and \(0\), so \(w(s)=2/5\) is a supersolution. If \(v<2/5\) and \(\mathsf A\) gives at most \(v\), then \(\xi=0\) and \(\xi+\zeta=1\), since \(2/5>v\) and \(1>v\); then \(\mathsf B\) gives \(2/5>v\). So no supersolution has \(w(s)<2/5\), and \(m(s)=2/5\) by Lemma~\ref{lem:values}(a); the computation is the same for products and for arbitrary laws on tuples, so the safety value is \(3/5\) with and without shared randomness.

\emph{Independent team: strict safety above \(3/5\) fails.} With the probabilities \(\alpha,\gamma\) of \(X\) for the two members, \(\xi=\alpha(1-\gamma)\) and \(\zeta=(1-\alpha)\gamma\). Since \(\mathsf A\) gives \(\frac25+\frac35(1-\xi-\zeta)\) at \(v=2/5\), a locally optimal product has \(\xi+\zeta=1\), that is, \((1-\alpha)(1-\gamma)+\alpha\gamma=0\), so \(\X_-(s)=\{XY,YX\}\). At \(XY\) the reply \(\mathsf A\) is tight and at \(YX\) the reply \(\mathsf B\) is tight, and each reaches \(D=\{\mathrm{bad},\mathrm{good}\}\) with probability one; so \(s\in\Pre_-(S,D)\) with \(d=1\), \(W_-=S\), and Theorem~\ref{thm:safety} (or Corollary~\ref{cor:singletons}) shows that strict safety above \(3/5\) fails at \(s\). Directly: against a policy, either some opponent gives \(\Pp(\Hit)>2/5\), or by Lemma~\ref{lem:onestep} the first product is \(XY\) or \(YX\), and the opponent that answers \(XY\) with \(\mathsf A\) and \(YX\) with \(\mathsf B\) ends play at the first step with \(\Pp(\Hit)=2/5\).

\emph{Shared randomness: strict safety above \(3/5\) holds.} A team that shares randomness may play \(XY\) with probability \(\pi_j\) and \(YX\) otherwise at step \(j\). The rows of \(\mathsf A\) and \(\mathsf B\) are then those of the state \(s\) of Example~\ref{ex:safety}, with \(XY\) in the role of \(XX\) and \(YX\) in the role of the other tuples, so the calendar \(\pi_j=4^{-j-1}\) gives \(\Pp(\Hit)<2/5\) against every opponent, by the argument of that example. So in the same arena strict safety at the value fails for the independent team and holds for a team that shares randomness.

\begin{example}[Reachability at the value; a team of one]\label{ex:reach}
States: live states \(e\) and \(s\), absorbing \(\mathrm{success}\in T\) and \(\mathrm{failure}\). The team has one member. At \(e\) it chooses Try or Wait and the opponent chooses Guard or Delay; at \(s\) the team has one action and the opponent chooses Lottery or Go.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
state & team & opponent & next state\\
\midrule
\(e\) & Try & Guard & failure\\
\(e\) & Try & Delay & success \(3/4\), failure \(1/4\)\\
\(e\) & Wait & Guard & success \(3/4\), failure \(1/4\)\\
\(e\) & Wait & Delay & stay\\
\(s\) & --- & Lottery & success \(1/2\), failure \(1/2\)\\
\(s\) & --- & Go & \(e\)\\
\bottomrule
\end{tabular}
\end{center}
\emph{Values.} \(r(e)=3/4\) and \(r(s)=1/2\). The vector \((3/4,1/2)\) on \((e,s)\) is a supersolution of \(F_+\): with Try probability \(\varpi\), Guard gives \(\frac34(1-\varpi)\) and Delay \(\frac34\varpi+\frac34(1-\varpi)=\frac34\), so \((F_+w)(e)=3/4\), and \((F_+w)(s)=\min\{1/2,3/4\}=1/2\). So \(r\le(3/4,1/2)\). A stationary Try probability \(\varpi>0\) guarantees exactly \(\frac34(1-\varpi)\) at \(e\): ``Delay before step \(j\), Guard at step \(j\)'' gives \(\frac34(1-(1-\varpi)^j)+(1-\varpi)^{j}\frac34(1-\varpi)=\frac34(1-\varpi(1-\varpi)^j)\ge\frac34(1-\varpi)\), with equality at \(j=0\), and Delay for ever gives \(3/4\). Letting \(\varpi\to0\) gives \(r(e)=3/4\). At \(s\) the same policy guarantees \(\min\{1/2,\frac34(1-\varpi)\}\), which is \(1/2\) for \(0<\varpi\le1/3\); so \(r(s)=1/2\), attained by a stationary policy.

\emph{The value at \(e\) is not attained.} Let a policy play Try with probability \(\varpi_j\) at the live history \(e^{j+1}\). If some \(\varpi_j>0\), let \(j\) be the first; the opponent plays Delay before step \(j\) (play stays at \(e\)) and Guard at step \(j\), which gives \(\frac34(1-\varpi_j)<\frac34\). If every \(\varpi_j=0\), Delay for ever gives \(0\).

\emph{The rank test.} \(D_+=\{\mathrm{success},\mathrm{failure}\}\). \(\X_+(e)=\{\varpi=0\}\), where Delay is tight (so is Guard) and returns to \(e\) with probability one, so \(e\) never enters a ranked core. At \(s\) Lottery is tight and goes to \(D_+\); Go gives \(r(e)=3/4>1/2\) and is not tight, with gap \(g=1/4\). Hence \(W_+=\{\mathrm{success},\mathrm{failure},s\}\), in agreement with Theorem~\ref{thm:reach}: the exit from the core by a reply that is not tight is allowed. With \(\delta=3/16<g\), the stationary policy \(\varpi=1/4\) guarantees \(u(e)=9/16\ge\frac34-\delta\), and the stitched policy attains \(\min\{1/2,9/16\}=1/2\) at \(s\). The condition \(\delta<g\) is not necessary: \(\varpi=1/3\) gives \(u(e)=1/2\), \(\delta=g\), and still attains \(1/2\) at \(s\); \(\varpi=1/2\) gives \(u(e)=3/8\) and only \(3/8\) at \(s\).

\emph{A fixed point that is not the guarantee.} For the policy ``always Wait'', the frozen one-step operator \(w\mapsto\bigl(\min\{3/4,w(e)\},\min\{1/2,w(e)\}\bigr)\) has the fixed point \((3/4,1/2)\), which equals \(r\) on both states; but the actual guarantee of always Wait is \((0,0)\) (Delay for ever, after Go at \(s\)), the least fixed point of that operator. It is a fixed point of the frozen operator of always Wait that is not the least one; that it coincides with \(r\), the least fixed point of \(F_+\), does not make it a guarantee. Stitching with such a fixed point instead of the actual guarantee would be wrong: with \(y\) equal to always Wait it would credit the stitched policy with \(3/4\) at \(e\), where its guarantee is \(0\).
\end{example}

\begin{example}[A team effect: anti-coordination]\label{ex:anti}
States: one live state \(s\), absorbing \(\mathrm{success}\in T\) and \(\mathrm{failure}\). Two team members choose \(X\) or \(Y\); the opponent chooses \(\mathsf L\) or \(\mathsf R\).
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
team tuple & reply \(\mathsf L\) & reply \(\mathsf R\)\\
\midrule
\(XY\) & success \(1/2\), failure \(1/2\) & stay\\
\(YX\) & stay & success \(1/2\), failure \(1/2\)\\
\(XX\), \(YY\) & failure & failure\\
\bottomrule
\end{tabular}
\end{center}
Let member~1 play \(X\) with probability \(\alpha\) and member~2 with probability \(\gamma\), and put \(\xi=\alpha(1-\gamma)=\Pr(XY)\), \(\zeta=(1-\alpha)\gamma=\Pr(YX)\).

\emph{The value of the independent team is \(r(s)=1/6\).} For \(w(s)=v\), \(\mathsf L\) gives \(\frac12\xi+v\zeta\) and \(\mathsf R\) gives \(v\xi+\frac12\zeta\). We show \((F_+w)(s)\le1/6\) at \(v=1/6\). By the symmetry that exchanges the members and the replies, assume \(\xi\ge\zeta\), that is, \(\alpha\ge\gamma\). Then the minimum is the value of \(\mathsf R\), \(\frac16(\xi+3\zeta)=\frac16 h(\alpha,\gamma)\) with \(h=\alpha+3\gamma-4\alpha\gamma\). On the triangle \(0\le\gamma\le\alpha\le1\), \(h\) is linear in \(\gamma\) with slope \(3-4\alpha\). If \(\alpha\ge3/4\), \(h\le h(\alpha,0)=\alpha\le1\). If \(\alpha<3/4\), \(h\le h(\alpha,\alpha)=4\alpha-4\alpha^2=1-(1-2\alpha)^2\le1\). So \((F_+w)(s)\le1/6\), \(w\) is a supersolution, and \(r(s)\le1/6\). Conversely, under the stationary product \(\alpha=\gamma=1/2\) each step, whatever the reply, reaches success with probability \(1/8\), stays with probability \(1/4\) and fails with probability \(5/8\); since this law does not depend on the opponent, every opponent strategy gives exactly \(\frac{1/8}{1-1/4}=\frac16\). So \(r(s)=1/6\), and the mixed product attains it.

\emph{Locally optimal products.} \(x\in\X_+(s)\) means \(3\xi+\zeta\ge1\) and \(\xi+3\zeta\ge1\). The computation above shows that, for \(\alpha\ge\gamma\), \(\xi+3\zeta=h\le1\) with equality only at \((\alpha,\gamma)=(1/2,1/2)\) and \((1,0)\) (equality in the two cases requires \(\alpha=1,\gamma=0\), respectively \(\alpha=\gamma=1/2\)); by symmetry \(\X_+(s)\) consists of the three products \(XY\), \(YX\) and \((1/2,1/2)\). It is not convex. At \(XY\) the reply \(\mathsf R\) is tight and stays at \(s\) with probability one, and at \(YX\) the same holds for \(\mathsf L\); so these products are locally optimal but guarantee \(0\). At \((1/2,1/2)\) both replies are tight and reach success with probability \(1/8\), so \(s\in\Pre_+(S,D_+)\) with this witness only, and \(W_+=S\). Among stationary products only \((1/2,1/2)\) attains the value.

\emph{Shared randomness.} A team that shares randomness can play \(XY\) and \(YX\) with probability \(1/2\) each; then each step, whatever the reply, reaches success with probability \(1/4\) and stays with probability \(1/2\), which guarantees \(1/2\). No policy can do better: at every step the probability of reaching success is at most half the probability of leaving \(s\), so the probability of \(\Hit\) is at most \(1/2\). So the value with shared randomness is \(1/2\), against \(1/6\) for the independent team.
\end{example}

\section{Related work and limits}\label{sec:related}

\paragraph{The problem and the model.}
The model, the pointwise meaning of ``strictly above'', and the logic IRATL are those of Brice, Henzinger, Montaseri, Shafiee and Thejaswini \cite{randomise}; team games without shared randomness on graphs go back to de Alfaro and Faella \cite{daf}, and the one-shot team-maxmin model to von Stengel and Koller \cite{vsk}. The limit-sure part of Problem~4 of \cite{randomise} and the \(\mathrm P^{\mathrm{NP}}\)-completeness of qualitative IRATL are due to \cite{limitsure}. Theorem~\ref{thm:safety} and Theorem~\ref{thm:safetycomplex} answer the threshold part of Problem~4. Lemma~\ref{lem:values} and Lemma~\ref{lem:others} use, for reachability, Lemma~1 and Theorems~1 and~3 of \cite{randomise}.

\paragraph{One player.}
For two-player concurrent games, values as least fixed points of the one-step operator are due to de Alfaro and Majumdar \cite{dam}, memoryless optimal safety strategies and memoryless \(\epsilon\)-optimal reachability strategies to Chatterjee, de Alfaro and Henzinger \cite{cdh}, and Hide-or-Run and the need for infinite memory for positive-probability safety to de Alfaro, Henzinger and Kupferman \cite{dahk}. Etessami and Yannakakis \cite{ey} study recursive Markov decision processes and recursive simple stochastic games, with termination values given by least fixed points of min-max equation systems; \cite{randomise} derive the square-root-sum hardness of the team threshold problem from this two-player case. Exact attainment of the reachability value is characterised by Bordais, Bouyer and Le Roux \cite{bbl} (Section~\ref{sec:reach}).

Asadi, Brice and Henzinger \cite{abh} treat strict guarantees at the value for one player against one opponent, in a model where past actions are observed (Section~\ref{sec:intro}). For a team of one, their characterisation \cite[Theorem~29]{abh} and Theorem~\ref{thm:safety} have the same form: a strict guarantee at the value fails exactly when the opponent, restricted to replies that keep the value, forces almost sure arrival at an absorbing state or a state of value zero (our set \(D\)) against locally optimal play. They differ in three respects. First, their locally optimal mixed actions form a convex polytope, and they use a point of its relative interior to define critical actions, which keep the value against all locally optimal actions at once; our set \(\X_-(s)\) of locally optimal products is not convex in general, and our predecessor lets the opponent's reply depend on the product, while requiring exactly zero probability of leaving the current set and progress bounded below uniformly over \(\X_-(s)\). Second, in their model histories contain both players' past actions; here they contain states only. Third, their witness, when one exists, is a statewise private mixture of two optimal memoryless strategies chosen by a coin at the start; our team members have no private memory, and our witness is a calendar on state histories. We do not claim that \(W_-\) for a team of one coincides with their set \(W\) on safety games; we have not checked it.

\paragraph{Complexity.}
The \(\ER\)-hardness of the non-strict one-shot threshold for two independently randomising team members is due to Hansen \cite{hansen} and, with the same two-copy device, to Brice, Henzinger and Thejaswini \cite{dicey}; Corollary~\ref{cor:weak} is a restatement of it in our setting. For one player, in the model of \cite{abh}, where past actions are observed, the strict strategy problem is in \(\ER\) and square-root-sum-hard for safety games, and polynomial with one non-absorbing state \cite{abh}. The small-parameter lemma is due to Bürgisser and Cucker \cite{bc} and to Schaefer and \v{S}tefankovi\v{c} \cite{ss}. The source problem ETR-INV is due to Abrahamsen, Adamaszek and Miltzow \cite{artgallery}. SEQ-QF and its completeness proof (Lemma~\ref{lem:seq}) follow SNSAT \cite{lms}, and the lower bound of Theorem~\ref{thm:logic} follows the registers of \cite[Appendix~D]{limitsure}. Existence of the minmax value of one player against independently randomising opponents in general stochastic games is due to Neyman \cite{neyman2003}.

\paragraph{Limits.}
The results concern finite arenas with explicitly tabulated rational transitions, histories of states only, and independent behavioural choices conditional on those histories. They do not treat private observations of states, private memory or hidden coordination devices, path objectives beyond next, until and always, or equilibria of nonzero-sum games. The set \(W_-\) is defined by questions about the algebraic numbers \(m(s)\); Theorem~\ref{thm:safetycomplex} decides strict safety without computing them, but we give no practical algorithm. The exact complexity of the strict reachability threshold problem \cite[Section~7]{randomise} is not addressed, and we do not claim that \(W_-\) for a team of one coincides with the set of \cite{abh}, which is defined in a model where past actions are observed.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the rank tests, the complexity results, the examples and the first version of the text and programs were obtained mainly with Astra~6.2; Claude Fable~5.2 checked the proofs, the programs and the credits to earlier work, and made the corrections that came out of the checks (precise definitions, written-out proofs, credits to earlier work, corrected citations). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Lemmas~\ref{lem:values}, \ref{lem:structure}, \ref{lem:onestep} and~\ref{lem:bands}, Theorem~\ref{thm:safety}, Proposition~\ref{prop:memory}, Corollary~\ref{cor:singletons}, Lemma~\ref{lem:wplus}, Theorem~\ref{thm:reach}, Theorem~\ref{thm:safetycomplex}, Lemma~\ref{lem:others}, Corollary~\ref{cor:weak}, Lemma~\ref{lem:seq}, Theorem~\ref{thm:logic}, the remarks of Sections~\ref{sec:safety} and~\ref{sec:reach} with their small games, Examples~\ref{ex:safety}, \ref{ex:reach} and~\ref{ex:anti}, and the game after Example~\ref{ex:safety} are proved in the text; the proofs contain no computer-assisted step. Quoted and not proved here: Lemma~\ref{lem:small}, from Bürgisser and Cucker \cite[Theorem~9.2]{bc} and Schaefer and \v{S}tefankovi\v{c} \cite{ss}, as recorded in Lemma~2.9 of \cite{compendium}, on which the membership part of Theorem~\ref{thm:safetycomplex} and through it the upper bound of Theorem~\ref{thm:logic} rest; the \(\ER\)-completeness of ETR-INV \cite[Theorem~7 of arXiv v4]{artgallery}, on which the hardness parts of Theorems~\ref{thm:safetycomplex} and~\ref{thm:logic} and of Lemma~\ref{lem:seq} rest; the existence of deterministic stationary optimal strategies for reachability in finite Markov decision processes \cite{puterman,bk}, used in Proposition~\ref{prop:memory}, Corollary~\ref{cor:singletons}, Theorem~\ref{thm:reach} and Lemma~\ref{lem:others}; the simulation of polynomial-time machines by polynomial-size circuits, used in Lemma~\ref{lem:seq}; the qualitative procedures of \cite{randomise,limitsure} and the \(\mathrm P^{\mathrm{NP}}\) bound of \cite{limitsure}, used in the upper bound of Theorem~\ref{thm:logic}; that numbers defined by first-order formulas over the reals are algebraic \cite{renegar}, used for fixed arenas in Theorem~\ref{thm:logic}; and standard results of probability (optional stopping, convergence of bounded supermartingales, recurrent classes of finite Markov chains, compactness of products of simplices). Nothing is only computed: the programs recompute the examples and check finite instances. No false statement was found in the first version of the text; the following points are now corrected. Several notions were not defined: what players observe, the merging of opponents, finite public memory, the input encoding, the ranked core and the iteration that computes it, the decision problems and the logic; all are now defined. The opponent's witness and the team's witness in Theorem~\ref{thm:safety}, the stitching and the forward direction of Theorem~\ref{thm:reach}, the band encoding and the transfer to guessed bands in Theorem~\ref{thm:safetycomplex} (now Lemma~\ref{lem:bands}), the reduction from ETR-INV, and the completeness of the sequential problem of Theorem~\ref{thm:logic}, which was only sketched (now Lemma~\ref{lem:seq}), are now written out. The memory statement is now stated in its stronger true form (Proposition~\ref{prop:memory}). A sentence that called the actual guarantee \(u\) essential for stitching was weakened. The introduction no longer suggests that Example~\ref{ex:safety} shows a team effect, and Example~\ref{ex:anti} was added. Credits were added, as listed below; in particular the one-player cases of the two characterisations, the one-shot core of the hardness proofs and the small-parameter lemma, which the first version presented without these sources, are now credited. The description of the follow-up \cite{limitsure} and the theorem number for ETR-INV were corrected, and the bibliographic data completed. Every number of the examples was also recomputed with separately written exact programs and solvers, the hardness gadget and the register game were rebuilt, and the rank tests were tried on further small games; all agree with the text. The programs that came with the first version reproduced their recorded output exactly, apart from line endings. References to \cite{randomise} (version~2, and the CAV version for Problem~4), \cite{limitsure}, \cite{abh}, \cite{dicey}, \cite{bbl}, \cite{artgallery} (version~4), \cite{jkm} and \cite{compendium} are to their arXiv versions; the published versions may differ. For Hansen's article \cite{hansen} we rely on the statement in entry GT7 of \cite{compendium} and have not checked it against the original article. The journal version of \cite{artgallery}, the articles of Bürgisser and Cucker, Schaefer and \v{S}tefankovi\v{c}, Renegar, de Alfaro, Henzinger and Kupferman, de Alfaro and Majumdar, de Alfaro and Faella, Chatterjee, de Alfaro and Henzinger, Etessami and Yannakakis, von Stengel and Koller, and Laroussinie, Markey and Schnoebelen, the chapter of Neyman, and the books of Puterman and of Baier and Katoen are cited only for what is standard knowledge about them or for what the works above report of them, and we have not checked these against the original texts. Before release the text was checked again, part by part; the resulting corrections changed no statement of a theorem, strengthened Corollary~\ref{cor:singletons} from single points to finite sets, and added the game after Example~\ref{ex:safety}.

\textbf{Earlier work:} The model, the logic, Problem~4 and the reachability parts of Lemma~\ref{lem:values} are due to Brice, Henzinger, Montaseri, Shafiee and Thejaswini \cite{randomise}; the limit-sure part of Problem~4, the \(\mathrm P^{\mathrm{NP}}\)-completeness of qualitative IRATL and the register construction followed in Theorem~\ref{thm:logic} are in \cite{limitsure}. For one player against one opponent, in a model where past actions are observed, strict guarantees at the value were characterised by Asadi, Brice and Henzinger \cite{abh}, who also give the finite-memory argument of Proposition~\ref{prop:memory}; we do not claim that \(W_-\) for a team of one coincides with their set. Theorem~\ref{thm:reach} for one player is Theorem~28 of Bordais, Bouyer and Le Roux \cite{bbl}, and for value one it is due to \cite[Theorem~5]{randomise}. Our nested test has the same form as the algorithm of de Alfaro, Henzinger and Kupferman for almost-sure reachability \cite{dahk}. The one-shot core of the hardness proofs, and Corollary~\ref{cor:weak}, are due to Hansen \cite{hansen} and to Brice, Henzinger and Thejaswini \cite{dicey}; Lemma~\ref{lem:small} is due to Bürgisser and Cucker \cite{bc} and Schaefer and \v{S}tefankovi\v{c} \cite{ss}; SEQ-QF follows SNSAT \cite{lms}. What the text adds is the team case: the set \(W_-\) and Theorem~\ref{thm:safety}, the ranked core for products, the reduction to strict safety exactly at the value, and the \(\PER\)-completeness of full quantitative IRATL.

\textbf{Limits:} The results hold for finite explicit arenas with rational transitions and histories of states only. We do not address the exact complexity of the strict reachability threshold problem, and we do not claim that \(W_-\) for a team of one coincides with the set of \cite{abh}. The fixed-arena algorithm of Theorem~\ref{thm:logic} has constants that depend on the arena, and no practical algorithm for \(W_-\) is given. Two quoted results (Lemma~\ref{lem:small} and the completeness of ETR-INV) carry the complexity bounds. The programs check finite instances only, and the checks share the limits of AI-assisted checking; the results have not yet been peer reviewed.

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python~3 and are at \url{https://github.com/tatashbar/independently-randomised-teams-strict-safety}, in the folder \texttt{code}; each is run from that folder with \texttt{python3 -I -B}. Six came with the first version. \texttt{equality\_examples.py} runs the nested test of Section~\ref{sec:safety} exactly on Example~\ref{ex:safety}, with the hazard value \(2/5\) as an input. \texttt{reach\_equality.py} and \texttt{iratl\_reference.py demo} run the rank iteration with predecessor answers that are written into the programs, and check arithmetic on the numbers of Example~\ref{ex:reach}; \texttt{iratl\_reference.py} also writes SMT-LIB queries for the value, predecessor and stationary threshold questions, and \texttt{verify\_iratl\_libz3.py} solves eighteen such queries on two demonstration games with a team of one, with a Z3 library. \texttt{hardness\_gate\_fixtures.py} checks the rows and the exact one-step drift identities of the gadget of Theorem~\ref{thm:safetycomplex} on a toy system, and \texttt{parity\_clock.py} the timing of the registers of Theorem~\ref{thm:logic} on a toy sequence. Added: \texttt{recompute\_examples.py} (needs \texttt{sympy}) recomputes the numbers of Examples~\ref{ex:safety} and~\ref{ex:reach} exactly (three statements of Example~\ref{ex:reach} are computed by the solver programs instead); \texttt{smt\_examples.py} solves the value and predecessor queries of both examples with the Z3 library; \texttt{safety\_rank\_engine.py} with \texttt{safety\_rank\_games.py} computes \(W_-\) in both orders of the fixed points on several small games, including those of Section~\ref{sec:safety}, with the infimum of progress over products taken on a grid; \texttt{reach\_exact\_suite.py} (needs the Python packages \texttt{z3-solver} and \texttt{numpy}) computes values, ranked cores and stitched policies exactly on small games, including Examples~\ref{ex:reach} and~\ref{ex:anti}; \texttt{gate\_check.py} and \texttt{clock\_check.py} (need \texttt{z3-solver}) rebuild the gadget of Theorem~\ref{thm:safetycomplex} from ETR-INV and the register game of Theorem~\ref{thm:logic} on toy instances; \texttt{anti\_coordination.py} checks Example~\ref{ex:anti}. The file \texttt{code/README.md} gives the command and run time of each program and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check finite instances.\par}

\end{document}